\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.28in,textheight=8.75in,centering,headheight=14pt,headsep=14pt]{geometry}
\usepackage{xcolor}
\definecolor{navy}{RGB}{26,62,88}
\definecolor{teal}{RGB}{12,96,94}
\usepackage[colorlinks,linkcolor=navy,citecolor=teal,urlcolor=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Sharp spatial estimates from geodesic observations in torus-symmetric vacuum spacetimes},pdfauthor={DALIANG ZHAO AND CHAO LIU},pdfsubject={Null derivatives, twist and marked spike limits}}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\arctanh}{\operatorname{arctanh}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Aa}{\mathcal A}
\newcommand{\Bb}{\mathcal B}
\newcommand{\Ptail}{\mathcal P}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{problem}{Problem}
\numberwithin{equation}{section}
\title[Sharp spatial estimates from geodesic observations]{Sharp spatial estimates from geodesic observations\\ in torus-symmetric vacuum spacetimes}
\author[D. Zhao and C. Liu]{DALIANG ZHAO AND CHAO LIU}
\date{}
\begin{document}
\begin{abstract}
We determine how much spatial information can be recovered from short
intervals of a single freely falling observer in a $\T^2$-symmetric
vacuum spacetime with nonzero twist. For horizontal timelike geodesics
and positive effective weights, the optimal scale in a weighted estimate for the incoming null derivative
is the reciprocal tail integral of the effective observation weight,
provided a separate pointwise bound holds. We prove necessity by
constructing smooth periodic vacuum solutions with two rapidly rotating
waves. One wave prescribes the energy on the initial interval and the
other controls the velocity of the geodesic. The two obstructions persist
as the integrated twist on the observer tends to zero.
We also give a restriction on recurrent spike limits in the circular
dual family. Equal null energies exclude one prescribed profile. For
a second profile, causality forces the limiting observer to end at the
pole of the inversion. For bounded wall counts of at least two, a gap in
the continued-fraction addresses gives a four-digit test for the depth
of the penultimate minimum. For a family coded by threes and fives,
the two constant words have equal axial occupation rates at exactly
one positive power. Adding both phases of a period-two word yields
one realization with nonconvergent normalized occupation at every
positive power on all nonexceptional geodesics ending on an axis.
\end{abstract}
\maketitle

\section{Introduction}

An observer approaching a spacelike singularity samples only one curve
in the quotient by the symmetry orbits. How much of a nearby spatial
slice can those observations control? This question matters when a
curvature transition occupies a narrow region. A spatial average may
miss it, and a projected geodesic moving close to a light ray may take a
long time to cross that region.

Consider a positive-area time interval in a vacuum spacetime with
two commuting spacelike Killing fields and nonzero twist. Every point
in a specified interval on the initial slice sends an inward null ray
to a horizontal timelike geodesic. Suppose that the observer controls
two weighted null energies on short time intervals. Which spatial
weights give a bound independent of the slab, the observation radius
and the initial velocity? In particular, we allow velocities arbitrarily
close to the speed of light.

\subsection{From spatial energy to observations and back}
The geometry of compact symmetry orbits was developed by Gowdy
\cite{Gowdy} and Chru\'sciel \cite{C90}. Moncrief's light-cone
estimates for Gowdy spacetimes \cite{Mon81} enter the global
foliation theory of Berger, Chru\'sciel, Isenberg and Moncrief
\cite{BCIM}. Isenberg and Weaver determined the lower end of the
areal range in the nonzero-twist case \cite{IW}. The weakly regular
theory of LeFloch and Smulevici \cite{LS1} allows spatial data of
finite energy. These results supply the geometric setting for the
present question.

Two estimates clarify the direction of the problem.
In Gowdy symmetry, LeFloch and Smulevici
\cite[Proposition~3.5]{LS2} construct traces of the connection on
uniformly timelike curves. In torus symmetry, Le Floch and LeFloch
\cite[(8.38)--(8.39)]{LLBV} control the spatial bounded variation
of a time integral at fixed spatial coordinate by initial norms
and geometric bounds. We start with time integrals on one moving
geodesic and estimate the energy on an initial interval. The factor
that converts observation time to spatial length can approach zero.
The geodesic equation controls this loss on part of the interval.
The remaining part gives rise to the tail integral below.

Geodesic asymptotics near a Gowdy singularity were studied by Beyer
and LeFloch \cite{BL}. In the expanding direction, the wave map
estimates of Ringstr\"om \cite{RWm} and the polarized estimates of
LeFloch and Smulevici \cite{LS3} give completeness results. The
expanding nonpolarized problem has its own stability and instability
phenomena \cite{RI,BIL}. In the contracting direction, Yangcheng Li
\cite{YLG} gives affine length estimates under compact areal
hypotheses. Our constants have to work across different solutions
on finite slabs, even if none of the corresponding observers is
followed all the way to the singularity.

\subsection{The result in brief}
Write $H$ for the normalization of the energy on the observer and
$\Omega$ for the effective weight of a short interval. Let
$L=1+\log(4/R)$ for an initial relative radius $R$. For the spatial
normalization $D(L)$ our answer is the pair of conditions
\begin{equation}\label{eq:overview}
 \sup_{s\ge1}sH(s)\Omega(s)<\infty,\qquad
 \sup_{L\ge1}D(L)\int_L^\infty\Omega(s)\dd s<\infty .
\end{equation}
At $D(L)=L$ the second follows from the first. At $D(L)=H(L)$ it can
fail. The first condition tests a concentration at one scale. The
second measures the accumulation over many scales when the twist is
extremely small.

The first condition, the estimate at $D(L)=L$, the case of
nondecreasing $H(s)/(1+s)$ at $D=H$, and an example where that last
estimate fails appear in \cite[\S\S96--97]{Long}. We retain the
geodesic equation and the oscillatory construction from that work.
Our main step is to realize the entire tail obstruction for an arbitrary
weight, with the initial radius prescribed exactly. This yields the
necessity of the second condition and the optimal scale. We include
the arguments for the common parts so that the proof can be checked
independently of the two construction manuscripts.

\subsection{The transition problem}
Kasner and Taub solutions \cite{Kasner,Taub} describe epochs and
individual transitions in the oscillatory picture of Belinskii,
Khalatnikov and Lifshitz \cite{BKL,BKL82}. Two formulations useful for
inhomogeneous solutions are the billiard description \cite{DHN} and
the local state space based on expansion normalization \cite{UEWE}.
Numerical evidence for local Mixmaster dynamics includes magnetic
models \cite{WIB} and twisted vacuum models \cite{BIW,Berger}.
Berger and Moncrief \cite{BM} constructed exact $U(1)$ examples
by transforming homogeneous solutions. Distinguishing local
oscillations from inherited homogeneous dynamics requires a test
on the four-dimensional metric.

In Gowdy symmetry Warren Li \cite{Li} proved a nonlinear bounce
law and posed the infinite-bounce problem for torus symmetry
\cite[Conjecture~1.4]{Li}. Zhao \cite{Count} gives relatively open
sets of Gowdy data with any prescribed finite number of bounces
on a common arc. To obtain infinitely many events in a single
solution, one must control the evolution between successive events.
For nonzero twist, Yi-kun Li \cite{YK} studies returns in a radial
family and Zhao \cite[Theorems~1--2]{Short} selects a cycle with
two alternating Kasner spectra. In the latter construction, the
off-axis limits are Bianchi~II metrics and exceptional directions
give recurrent spikes. The construction in
\cite[Theorem~54.1]{Long} retains a quantitative lower bound for
the independence of two curvature differentials at infinitely many
minima. This distinction matters because independence at every finite
event can be lost in a smooth limit.

We use the section numbers of the 502-page manuscript \cite{Long}
when referring to its constructions. Theorems~\ref{thm:main}
and~\ref{thm:spike} are proved below. The application of
Proposition~\ref{prop:digits} to spacetime minima uses the convergence
statement specified in Section~\ref{sec:gap}. We cite recent preprints
for comparison and identify their claims separately from the inputs
to our proofs.

Section~\ref{sec:spikes} treats a second question about observation.
It excludes two specified marked limits in the circular family under
an explicit mean twist bound. Section~\ref{sec:gap} decides a threshold for the curvature minima
of coded solutions. Sections~\ref{sec:problems} and~\ref{sec:further} discuss the
remaining questions about recurrence, stability, curvature measurements
and finite twist. We distinguish these questions from the uniform
estimate proved here. Section~\ref{sec:power} uses the occupation
formula of \cite[\S83]{Long} to answer Problem~\ref{p:powers}.

\section{The observation problem}\label{sec:statement}
\subsection{Geometry and signs}
On a positive-area slab use a lift of the quotient circle, with metric
$e^{2\psi}(-c^2dt^2+d\theta^2)$, $c>0$. Here $t$ is the square root of
the orbit Gram determinant and increases towards the future. In a twist
basis the orbit metric is
\[
 e^{2U}(dz^1+B\,dz^2)^2+t^2e^{-2U}(dz^2)^2 .
\]
In the full metric one replaces $dz^i$ by $dz^i+\Aa^i$ for connection
forms on the quotient. Fix a nonzero reconstruction constant $k$.
Use the hyperbolic plane with metric $dp^2+e^{2p}dB^2$ and put
\begin{align*}
 p&=2U-\log t,\qquad \Phi=(p,B),\qquad e=\partial_p,\\
 T&=t\partial_t,\quad X=tc\partial_\theta,\quad L_\pm=T\pm X,\qquad
 F=\frac{k^2e^{2(\psi+U)}c^2}{2t^2},\\
 V&=T\Phi,\qquad S=X\Phi,\qquad Z_\pm=V\pm S,\qquad W_\pm=Z_\pm+e .
\end{align*}
All target norms use this hyperbolic metric. For example, the scalar
curvature of an area slice divided by the square of one third of its
mean curvature is
\[
 J=-\frac{72|S|^2}{(3+|V|^2+|S|^2+2F)^2}.
\]
Indeed in units of the normal logarithmic area derivative, the orbit
block of the second fundamental form has squared norm
$(1+|V|^2)/2$, the two mixed entries together contribute $F$, and the
trace has magnitude $(3+|V|^2+|S|^2+2F)/4$. The vacuum constraint gives
the formula. The difference $2S=W_+-W_-$ explains the use of both
null derivatives.

Fix a future-directed unit timelike geodesic with zero momenta along
both Killing fields. Its projection $\theta=\gamma(t)$ is a geodesic
of the quotient metric, by elimination of the two cyclic velocities.
Put $u=\log(t/t_0)$ and set
\[
 v=\gamma'(t)/c(t,\gamma(t)),\quad f(u)=F(t,\gamma(t)),\quad
 d\mu_\sigma=(1+\sigma v)\,du,\qquad \sigma=\pm1 .
\]
Thus $|v|<1$. A subscript $\gamma$ denotes evaluation on the graph.
The relative optical distance on the initial slice is defined by
\[
 \int_{\gamma(t_0)}^{\theta(P_r)} \frac{d\theta}{c(t_0,\theta)}
              =\sigma t_0 r,\qquad 0\le r\le R\le4.
\]
The chosen side has sign $\sigma$. The inward ray from $P_r$ has
tangent $L_{-\sigma}$ in logarithmic time and carries $W_\sigma$.
Require that every such ray meet the graph on the same lift within
the slab. On each segment up to first meeting, and on the entire
observed graph, require
\begin{equation}\label{eq:small}
        F\le 1/8,\qquad \int F\dd u\le1 .
\end{equation}
No common upper bound on the slab length or on the terminal derivatives
is imposed.

\subsection{Weights and uniformity}
Let $H$ be continuous and nondecreasing on $[0,\infty)$, with
\begin{equation}\label{eq:H}
 H(s)\ge1+s,\qquad H(2s)\le C_H H(s),\qquad
 \int_0^\infty\frac{ds}{H(s)}=\infty .
\end{equation}
Let $\omega$ be finite, nonnegative and nonincreasing on $[1,\infty)$.
Define
\[
 \ell(z)=1+\max(0,\log(1/z)),\quad
 \Omega(s)=\inf_{y\ge s}e^{y-s}\omega(y),\qquad
 \Ptail(L)=\int_L^\infty\Omega(s)\dd s .
\]
On every interval $I$ of $u$-length in $(0,1]$, for \emph{both} signs,
assume
\begin{equation}\label{eq:test}
 \int_I \frac{|W_\sigma|_\gamma^2}{H(-\log f)}\dd\mu_\sigma
               \le C_0\omega\bigl(\ell(\mu_\sigma(I))\bigr).
\end{equation}
Use any positive function $D$ on $[1,\infty)$ satisfying
$D(L)\le C_D e^L$. No continuity or monotonicity of $D$ is required. If
$\Omega(1)>0$ it suffices to assume $D$ locally bounded, as explained
after the lower bound.
Write $G=-\log F$ and $L=1+\log(4/R)$. The estimate under consideration is
\begin{equation}\label{eq:spatial}
 \mathcal E_D(R)=\int_0^R
 \frac{|W_\sigma(P_r)|^2}{1+H(G(P_r))/D(L)}\dd r\le C .
\end{equation}
Uniformity means that for each finite $C_0$ a single $C$ works for
all smooth periodic vacuum solutions, slabs, geodesics, sides and radii
as above. It may depend on $H,\omega,D$ and $C_0$.

\begin{thm}[Sharp spatial scale]\label{thm:main}
The estimate \eqref{eq:spatial} is uniform if and only if
\begin{equation}\label{eq:criteria}
 \Aa_*:=\sup_{s\ge1}sH(s)\Omega(s)<\infty,\qquad
 \Bb_D:=\sup_{L\ge1}D(L)\Ptail(L)<\infty .
\end{equation}
If either condition fails, the examples can have a common prescribed
$k\ne0$ and graph twist integral tending to zero. If $\Aa_*<\infty$
and $\Bb_D=\infty$, the radii can be taken to tend to zero.
\end{thm}

\begin{cor}\label{cor:optimal}
Suppose $\Aa_*<\infty$ and $\Omega(1)>0$. The largest scale up to
constant factors is $D_{\rm opt}(L)=1/\Ptail(L)$. In particular,
$D=L$ always works under the first condition.
\end{cor}
\begin{proof}
The envelope satisfies $\Omega(s+h)\ge e^{-h}\Omega(s)$ for $h\ge0$.
Consequently $\Ptail(L)\ge\Omega(L)\ge e^{1-L}\Omega(1)$.
The other bound $\Ptail(L)\le\Aa_*/L$ follows from $H(s)\ge s$.
Apply Theorem~\ref{thm:main}.
\end{proof}

For $\omega(s)=s^{-q}$ with $q\ge0$ and $H(s)=1+s$ the envelope
equals $\omega$ for $s\ge\max(1,q)$. Thus the threshold is $q\ge2$,
and at and above the threshold the largest scale grows like $L^{q-1}$.
The construction in Section~\ref{sec:tail} is needed when $H$ grows
irregularly or $\omega$ has rapid drops.

\section{Transport and the upper bound}\label{sec:upper}
\subsection{The reduced equations}
We record the identities used below, in the conventions of
\cite[\S\S12,89,93,96]{Long}. The characteristic calculation uses
the light-cone method of \cite{Mon81,BCIM}. The shift by $e$ collects
the nonzero-twist terms in the null equations. With $\nabla$ the pulled-back target
connection, the vacuum reduction gives
\begin{align}
 T\log c&=-F,&
 L_\pm\log F&=\tfrac12|W_\pm|^2-2-F,\label{eq:F}\\
 \nabla_{L_\mp}Z_\pm&=(Z_\pm-Z_\mp)/2-FW_\pm,&
 [T,X]&=(1-F)X.\label{eq:Z}
\end{align}
For example, in null coordinates $a,b$ with
$L_+=(t/t_a)\partial_a$, $L_-=(t/t_b)\partial_b$, one has
$t_{ab}=Ft_at_b/t$ and
$\nabla_a\Phi_b=-(t_a\Phi_b+t_b\Phi_a)/(2t)-(t_{ab}/t)e$.
These give \eqref{eq:Z}. The constraints are equivalently
\[
 T\psi=(|V|^2+|S|^2-1)/4+F/2,\qquad
 X\log(ce^\psi)=\langle V,S\rangle/2 .
\]
Substitution in the definition of $F$ gives its two logarithmic
derivatives. In the orthonormal target frame $(\partial_p,e^{-p}\partial_B)$
the identity $\nabla_w e=w-\langle w,e\rangle e$ yields
\begin{equation}\label{eq:reflection}
 \nabla_{L_\mp}W_\pm=(1/2-F)W_\pm+
               \tfrac12\bigl(W_\mp-2\langle W_\mp,e\rangle e\bigr).
\end{equation}
The last term is half an isometric reflection.

It suffices to take the left side $\sigma=-1$. Reflect the quotient
coordinate and interchange the signs for the other side.
Let $x$ be the initial relative distance to the left, extended as a
constant along positive rays. Write
\[
 P=W_+,\quad Q=W_-,\quad n=|P|,\quad m=|Q|,\qquad
 J_0(u,x)=\exp\left(\int_0^u F(w,x)\dd w\right).
\]
The letters $P,Q$ in these sections denote target vectors. From the
commutator and the initial orientation,
\begin{equation}\label{eq:chart}
 L_+=\partial_u,\qquad L_-=\partial_u+b\partial_x,\qquad
 b=2e^u/J_0 .
\end{equation}
Indeed $b(0,x)=2$ and $\partial_u\log b=1-F$.
Let $x(u)$ denote the label hit by the observer. Then
\begin{equation}\label{eq:motion}
 Y=e^u(1-v),\qquad x'(u)=Y/J_0(u,x(u)),\qquad x(0)=0.
\end{equation}
It is strictly increasing. Up to $x(U_*)=R$ we have
$\int_0^{U_*}Y\dd u\le eR$ by \eqref{eq:small}.

Let $\eta=\arctanh v$. In the quotient orthonormal frame
$e^{-\psi}(c^{-1}\partial_t,\partial_\theta)$ the geodesic equation is
$\eta'=-X\log(ce^\psi)-vT\psi$. Substituting the constraints gives
\begin{equation}\label{eq:geo}
 \eta'=\frac{(1-v)(|Z_-|^2-1)-(1+v)(|Z_+|^2-1)}8-\frac{vf}2 ,
 \qquad (\log Y)'=1-(1+v)\eta' .
\end{equation}
Here and below fields in observer equations are evaluated on the graph.
Since $|Z_-|^2-1\le2m^2+1$ and $|Z_+|^2-1\ge-1$, it follows that
\begin{equation}\label{eq:gain}
           (\log Y)'\ge3/8-\tfrac12(1-v)m^2 .
\end{equation}
In fact the terms independent of $m$ are at least
$1-(1+v)/4+(1+v)vf/2\ge3/8$.

\subsection{The effective weight}
The envelope obeys
\begin{equation}\label{eq:envelope}
 e^{-h}\Omega(s)\le\Omega(s+h)\le\Omega(s)\le\omega(s)
                 \quad(h\ge0).
\end{equation}
The lower bound follows by restricting the infimum and the upper one
by writing the infimum in the variable $y-s$. In particular it is either
positive everywhere or identically zero. Condition \eqref{eq:test}
continues to hold with $3C_0\Omega$ in place of $C_0\omega$.
Indeed, put $s=\ell(\mu_\sigma(I))$, take $y\ge s$ and split $I$ into
$\lceil2e^{y-s}\rceil$ intervals of equal $\mu_\sigma$-mass. Each mass
is at most $e^{1-y}$ since the original mass is at most $2e^{1-s}$.
Apply the test on every piece and take the infimum. This argument
accounts for drops in the original weight.

\subsection{From an interval of feet to the graph}
For a point $P_r$ reaching the observer at time $u$, put $z=G(P_r)$
and $g(u)=-\log f(u)$. Transport \eqref{eq:reflection} in a parallel
frame on the positive ray. With $I(w)=\int_0^wF(s,r)\dd s$ this gives
\[
 m(0,r)\le e^{-u/2+I(u)}m_\gamma(u)
       +\tfrac12\int_0^u e^{-w/2+I(w)}n(w,r)\dd w .
\]
Along the ray $n^2=4+2F-2\partial_u G$. Integration by parts and
$G\ge0$ give $\int_0^u e^{-w/2}n^2\dd w\le9+2z$.
By Cauchy--Schwarz and \eqref{eq:small},
\[
 m(0,r)^2\le C(1+z)+2e^{-u+2I(u)}m_\gamma(u)^2 .
\]
After division by $1+H(z)/D(L)$ the first term integrates to at most
$C R D(L)\le 4e C C_D$. Use \eqref{eq:motion} in the second. It remains to
bound
\begin{equation}\label{eq:graph}
 \int_0^{U_*}\frac{m_\gamma(u)^2}{1+H(z(u))/D(L)}\dd\mu_-(u),
               \qquad z(u)=G(0,x(u)).
\end{equation}
The Jacobian cancels the factor $e^{-u}$, a cancellation that would be
lost with a uniform estimate for the graph speed.

\subsection{Two ranges of the graph twist}
Suppose \eqref{eq:criteria} holds. By \eqref{eq:F}, $G'\le3$ on
the rays and on the graph, the latter by convex combination.
In particular $g(u)\le z(u)+3u$. The set where $g(u)>6(L+u)$
is an initial interval, possibly empty. On it $z\ge g/2$ and
\[
 \frac{H(g)}{1+H(z)/D(L)}\le C_H D(L).
\]
Each interval in $[j,j+1]$ has $\mu_-$-mass at most $eR e^{-j}$ by
\eqref{eq:motion}. Its $\ell$ is at least $\max(1,L+j-4)$.
Thus the initial part of \eqref{eq:graph} is bounded by
\[
 C D(L)\sum_{j\ge0}\Omega(L+j)
   \le C D(L)(\Omega(L)+\Ptail(L))\le 2C\Bb_D .
\]
Here we used \eqref{eq:envelope} to absorb a bounded shift.

On the remaining interval $g\le6(L+u)$. For every subinterval $I$ there
inside $[j,j+1]$, doubling and the same mass estimate give
\begin{equation}\label{eq:rough}
 \int_I m_\gamma^2\dd\mu_-\le C H(L+j)\Omega(L+j)
                            \le C/(L+j).
\end{equation}
For $u\le w$ in this final interval, integrate \eqref{eq:gain} and sum
\eqref{eq:rough}. The logarithm of $Y(w)/Y(u)$ is at least
$3(w-u)/8-C(1+\log(1+w-u))$, hence
$Y(w)\ge c_1 e^{(w-u)/8}Y(u)$. For $u\le U_*-1$ integrate in
$w\in[U_*-1,U_*]$ to obtain
$Y(u)\le C R e^{-(U_*-u)/8}$. On the last unit interval use just
$\int Y\le eR$. It follows that every unit or shorter window in the
final interval has $\mu_-$-mass at most $CR e^{-U_*/8}$.
This also covers a final interval shorter than one.

Apply \eqref{eq:test} again with this new mass bound. Every nonempty
window now has $\ell\ge\max(1,c_2(L+U_*))$ with a fixed $c_2>0$.
Summing without the spatial denominator costs at most
\[
 C(1+U_*)H(L+U_*)\Omega(\max(1,c_2(L+U_*)))\le C'\Aa_* .
\]
Doubling compares the two arguments of $H$ in the last step.
This proves the upper bound in Theorem~\ref{thm:main}.

\section{Periodic solutions for the lower bounds}\label{sec:periodic}

We give the realization argument because a pair of scalar transport
inequalities need not arise from a vacuum metric. The following version
of the construction of \cite[\S94]{Long} allows the two amplitudes to
vary independently. Complex components are taken in the frame of
Section~\ref{sec:upper}. In particular reflection in \eqref{eq:reflection}
acts as negative complex conjugation.

The use of fast oscillations in exact vacuum solutions has a long
history. Burnett \cite{Burnett} studied the high-frequency limit,
Green and Wald \cite[\S III]{GW} gave a vacuum Gowdy example, and
Huneau and Luk \cite{HL} constructed several families of waves under
polarized $U(1)$ symmetry. Weak limits and effective stresses have been
studied for torus symmetry \cite{LL,LLstab} and for wave map systems
arising in vacuum reductions \cite{HL2,GT}. Here the frequency is
chosen after the slab and the desired accuracy. The estimates below
control both amplitudes pointwise on that slab, which lets us prescribe
the energy seen during individual observation intervals.

\begin{lem}[Two transported phases]\label{lem:waves}
Fix $T_1>0$, $R>0$, $d(u)=2(e^u-1)$ and $l=-d(T_1)-2$.
On a neighborhood of $[l,R]$ prescribe smooth real amplitudes $A,B_0$
and $F_0>0$ with
\begin{equation}\label{eq:init}
             (\log F_0)_x=(B_0^2-A^2)/4 .
\end{equation}
For any $\epsilon_0>0$ there is a smooth periodic vacuum solution with
the prescribed $k\ne0$ and, on this initial interval,
$P_0=Ae^{i\lambda x}$, $Q_0=B_0 e^{i\lambda x}$ and $F=F_0$.
On $0\le u\le T_1$, $l+d(u)\le x\le R$, it satisfies
\begin{equation}\label{eq:compare}
 |P-P^\circ|+|Q-Q^\circ|\le\epsilon_0,\qquad
 P^\circ=e^{u/2-I}A(\xi)e^{i\lambda\xi},\qquad
 Q^\circ=e^{u/2}B_0(x)e^{i\lambda x}/J_0 .
\end{equation}
Here $\xi$ is the initial foot of the actual negative ray through
$(u,x)$ and $I$ is its integrated twist. The frequency is chosen
after fixing the data amplitudes and the slab.
\end{lem}

\begin{proof}
In the chart \eqref{eq:chart} the equations are
\begin{align}
 \partial_u Q&=(1/2-F-i\im P)Q-\overline P/2,\notag\\
 L_- P&=(1/2-F-i\im Q)P-\overline Q/2,\label{eq:system}\\
 \partial_u\log F&=|P|^2/2-2-F,\qquad \partial_u\log J_0=F .\notag
\end{align}
Start with $J_0=1$. For periodic initial data integrate
$p_x=\re(Q_0-P_0)/2$ and $B_x=e^{-p}\im(Q_0-P_0)/2$ first on
the original interval, slightly enlarged. Take a smooth real function
$\tau$ on a sufficiently long circle equal to $x$ on $[l,R]$ and
valued in the enlarged interval. Such a function is obtained by
cutting off $x$ to zero outside the specified interval. Extend
$p,B,F_0$ by composition with $\tau$. With
$V_0=(P_0+Q_0)/2$, $D_0=(Q_0-P_0)/2$, use
\[
             V_0(\tau)-\tau'D_0(\tau),\qquad
             V_0(\tau)+\tau'D_0(\tau)
\]
as the two extended vectors. Their squared norm difference and their
difference acquire the same factor $\tau'$. This proves the three
initial constraints by the chain rule.

For completeness, the system for $P,Q,\log F,\log J_0$ has smooth
diagonal transport speeds. Local smooth existence follows by the
characteristic iteration for quasilinear transport. More explicitly,
freezing the speeds and sources at the previous iterate gives a common
$C^2$ bound for short time by differentiating twice. Differences in
$C^0$ contract after shortening the time, since the coefficient
difference multiplies a bounded first derivative. Interpolation gives
a classical solution. The following continuation bounds also propagate
higher regularity. Taking norms in the first two equations bounds both
lengths by $e^u$ times their joint initial maximum. The scalar equations
bound $F,J_0$ and their reciprocals on finite slabs. The defect
$C=L_-\log F-|Q|^2/2+2+F$ satisfies
$\partial_u C=(1-2F)C$ by \eqref{eq:system}, with $C(0)=0$. Thus
\begin{equation}\label{eq:constraint}
       \partial_x\log F=J_0 e^{-u}(|Q|^2-|P|^2)/4 .
\end{equation}
This bounds $F_x$, then $(J_0)_x,b_x$. The differentiated vector
equations give linear estimates for the first derivatives. At order
$j$ the constraint uses vector derivatives only through order $j-1$.
Induction and Gronwall give continuation to every fixed $T_1$.

We verify reconstruction. Recover $p,B$ by imposing
\[
 L_\pm p=\re W_\pm-1,\qquad L_\pm B=e^{-p}\im W_\pm .
\]
For each right-hand pair $v_\pm$, substitution in \eqref{eq:system}
gives $L_+v_--L_-v_+=(1-F)(v_--v_+)$. Integrating the positive
equation therefore propagates the negative one and preserves
periodicity. Set $U=(p+\log t)/2$. In null coordinates $a=-\xi$,
$w=x$, we have $t_a>0$, $t_w=t_0J_0/2>0$ and
\[
 t_{aw}=Ft_at_w/t,\qquad e^{2\nu}=8Ft^2t_at_w/k^2 .
\]
Take the quotient metric $-e^{2(\nu-U)}da\,dw$. The equations for
the two potentials, together with the logarithmic derivative of
$e^{2\nu}$, give
\begin{align*}
 U_{aw}&=-(t_aU_w+t_wU_a)/(2t)+e^{2p}B_aB_w/2,\\
 B_{aw}&=(t_aB_w+t_wB_a)/(2t)-2(U_aB_w+U_wB_a),\\
 2\nu_a&=t_{aa}/t_a+t_a|P|^2/(2t),&
 2\nu_w&=t_{ww}/t_w+t_w|Q|^2/(2t),\\
 2\nu_{aw}&=(t_at_w/t^2)(-3F-\re(PQ)/2).
\end{align*}
For the last line differentiate the first constraint in $w$ and use
$L_-|P|^2=(1-2F)|P|^2-\re(PQ)$. Together with
\[
 d\Aa^2=-\frac{k e^{2\nu}}{2t^3}\,da\wedge dw,\qquad
 d\Aa^1=-B\,d\Aa^2 ,
\]
these are the conformal vacuum equations of
\cite[(2.7)--(2.10)]{BCIM} in coordinates
$((a+w)/2,(a-w)/2)$ with unit scale. Integrate the periodic densities
in $(u,x)$ with zero $du$ components to obtain global connection
forms. A label period acts by opposite translations on $a,w$.
This yields a smooth metric with spatial topology $\T^3$.
The argument needs only this slab. Passage to the maximal globally
hyperbolic development uses the Cauchy theory of
\cite{CBG,Sbierski}.
An orthogonal areal coordinate is obtained by transporting a spatial
coordinate along the area normals. The horizontal quotient geodesics
lift by integrating $dz^i=-\Aa^i$ along them.
In the ray chart $T=\partial_u+(b/2)\partial_x$ and $X=-(b/2)\partial_x$,
so $X|_{u=0}=-\partial_x$ fixes the initial distance $r=x$ for a
launch from zero. Moreover
$(-g^{-1}(d\log t,d\log t))^{-1}=e^{2(\nu-U)}t^2/(4t_at_w)$,
which recovers the prescribed $F$ in the orthogonal coordinates.

It remains to prove \eqref{eq:compare}. Since $0<b\le2e^u$, both
backward rays stay in the indicated trapezoid. The length and first
scalar derivative bounds there are independent of $\lambda$ for the
fixed slab and amplitudes. Differentiating
$L_-\xi=0$, $L_-I=F$ bounds $\xi_x,I_x$ uniformly. In particular
\begin{equation}\label{eq:foot}
 L_-\log(b\xi_x)=1-F,\qquad
             \partial_u\xi=-b\xi_x=-2e^{u-I}.
\end{equation}
The comparison fields solve the two diagonal linear equations with
coefficient $1/2-F$ along their respective rays. The residual in the
$Q$ equation has phases $\pm\lambda\xi$ along fixed $x$, and the
residual in the $P$ equation has phases $\pm\lambda x$ on a negative
ray. The phase speeds before multiplication by $\lambda$ are bounded
away from zero by \eqref{eq:foot} and $L_-x=b$. Their derivatives
and the first derivatives of the nonoscillatory factors are bounded.
One integration by parts on each ray segment bounds each integrated
residual by $C/\lambda$. Subtracting the integral equations, with
the true $F,b$ kept fixed, bounds the supremum error at $u$ by
$C/\lambda$ plus $C$ times its time integral. Gronwall proves the lemma.
\end{proof}

\section{Concentration at one scale}\label{sec:single}

We first prove necessity of $\Aa_*<\infty$. This is the fixed-radius
argument of \cite[\S96]{Long}, written to allow any positive value of
$D(1+\log4)$. If $\Aa_*=\infty$, doubling gives a sequence $N\to\infty$
for which
\[
 a=\min\{1/100,H(N)\Omega(1000N)\},\qquad Na\longrightarrow\infty .
\]
Indeed take $N=s/1000$ along a sequence witnessing divergence.
Put $\varepsilon=e^{-N}$, and choose $0<\delta<1/32$. Let
$0\le\chi\le1$ be smooth, zero up to $1/3$ and one from $1/2$ on.
On $[0,1]$ prescribe
\[
 M(x)=\sqrt{\frac{a}{x+\varepsilon}}\,
 \chi\left(\frac{\log((x+\varepsilon)/\varepsilon)}{N}\right),
 \quad F_0(x)=\delta\exp\left(-\frac14\int_x^1 M(s)^2\dd s\right).
\]
Use $A=0$, $B_0=M$ in Lemma~\ref{lem:waves}, extending $M$ by zero
to the left and $F_0$ constantly there. Take $T_1=100N$, $R=1$ and
$\epsilon_0^2\le\min(1/100,\Omega(1000N))$. Then $n\le\epsilon_0$,
$F\le F_0 e^{-u}$ and $1\le J_0\le e^\delta$.

Start at $x=0$ with $Y(0)=\varepsilon$. A finite initial rapidity
stays finite on each compact slab by \eqref{eq:geo} and smoothness.
Until first reaching $1$, \eqref{eq:geo} gives $(\log Y)'\le2$,
using $|Z_-|^2-1\ge-1$ and $|Z_+|^2-1\le2\epsilon_0+\epsilon_0^2$.
Since $dY/dx=J_0(\log Y)'$, this gives $Y\le3(x+\varepsilon)$.
Consequently
\[
 (1-v)m^2\le2YM(x)^2+4\epsilon_0^2\le6a+4\epsilon_0^2 .
\]
By \eqref{eq:gain}, $(\log Y)'>0.32$. Hence
$0.32(x+\varepsilon)\le Y\le3(x+\varepsilon)$ and
\[
 1/4\le\frac{d}{du}\log\frac{x+\varepsilon}{\varepsilon}\le3.
\]
First arrival occurs before $100N$. Stop the slab there. All the
specified rays meet the observer. Its first encounter with the
support of $M$ occurs no earlier than $N/9$. As
$\int_0^1M^2\dd x\ge Na/2$, the graph twist integral is bounded by
$\delta(e^{-Na/8}+e^{-N/9})$, which tends to zero.

On this support $g\ge N/9$, while off it $m\le\epsilon_0$. It follows
that $(1-v)m^2/H(g)\le C\Omega(1000N)$. Every window of length
$0<d\le1$ has $\mu_-$-mass at least $de^{-101N}$. Inequality
\eqref{eq:envelope} thus gives $\Omega(\ell(\mu_-))\ge d\Omega(1000N)$.
For the positive sign use $n\le\epsilon_0$ and
$\Omega(\ell(z))\ge\Omega(1)\min(1,z)$. Both tests have a common
constant. Finally $G_0'=-M^2/4$ in the label coordinate, where
$G_0=-\log F_0$. The initial integral is
\[
 4\int_{\log(1/\delta)}^{G_0(0)}
              \frac{ds}{1+H(s)/D(1+\log4)} .
\]
It diverges by \eqref{eq:H}. This obstruction persists however small
the fixed positive value of the spatial scale is.

\section{Accumulation over many scales}\label{sec:tail}

Assume henceforth that $\Aa_*<\infty$ and $\Bb_D=\infty$.
Then $\Omega(1)>0$. Take $L\to\infty$ so that, with $p_*=\Ptail(L)$,
\begin{equation}\label{eq:sequence}
 D(L)p_*\longrightarrow\infty,\qquad
 \Omega(1)e^{1-L}\le p_*\le\Aa_*/L .
\end{equation}
The sequence must escape compact intervals since $D(L)\le C_D e^L$.
We take $L$ large and use precisely $R=4e^{1-L}<1$. In particular no regularity of
$D$ can be hidden in a change of radius.

\subsection{A smooth distribution of the observation times}
The next lemma addresses a difficulty with irregular weights. Assigning
very little mass to a short interval may move the argument of $\Omega$
far past the intended scale. We retain a fixed fraction of the tail
while controlling this change of argument.

\begin{lem}\label{lem:shape}
There are $T_1\ge1/4$, $s_*=L+2T_1$, and a smooth positive function
$q$ on $\R$ such that, with absolute constants,
\begin{align}
 &\log s_*=O(L),\qquad H(s_*)\le C\log^2(e+s_*)/p_*,
                                                     \label{eq:Hstar}\\
 &0<\frac{c_3}{(1+T_1)\log^2(e+T_1)}\le q\le1,\qquad
  |(\log q)'|\le C\log(e+T_1),                        \label{eq:qder}\\
 &c_4\le\int_0^{T_1}q(u)\dd u\le C.                  \label{eq:qmass}
\end{align}
In \eqref{eq:Hstar} constants may depend on the fixed weights.
For every $I=[a,a+d]\subset[0,T_1]$, $0<d\le1$, writing
$\bar q=d^{-1}\int_Iq$, one has
\begin{equation}\label{eq:masslemma}
 \Omega\bigl(\ell(c_5 d R e^{-a}\bar q)\bigr)
                \ge c_6\, d p_* \bar q
\end{equation}
for each fixed $c_5>0$, with $c_6$ allowed to depend on $c_5$.
\end{lem}

\begin{proof}
Put $w(u)=\Omega(L+2u)/p_*$ for $u\ge0$. Then $w\le1$,
$\int_0^\infty w=1/2$ and $\log w$ is $2$-Lipschitz by
\eqref{eq:envelope}. Choose a fixed $\delta_0>0$ so small that
$\delta_0\int_0^\infty ((1+u)\log^2(e+u))^{-1}\dd u<1/20$.
Take $T_1$ to be the last point with
\[
        w(T_1)\ge\frac{\delta_0}{(1+T_1)\log^2(e+T_1)} .
\]
Such a point exists by the mass bound. The set is compact since
$w(u)\le\Aa_*/(p_*(L+2u)^2)$. Thus
$\int_0^{T_1}w\ge9/20$ and $T_1\ge9/20$.
The last-point inequality and $\Aa_*<\infty$ give
\[
 H(s_*)\le\frac{\Aa_*(1+T_1)\log^2(e+T_1)}
                  {\delta_0 p_*s_*}.
\]
This gives the second bound in \eqref{eq:Hstar}. Since $H(s_*)\ge s_*$
and $p_*\ge\Omega(1)e^{1-L}$, it also gives the first.

On $[0,T_1]$ replace $w(u)$ by $w(T_1)$ wherever
$w(u)<e^{-u}/100$, leaving it unchanged elsewhere. Call the resulting
function $q_0$ and extend it constantly beyond each endpoint.
Convolve $\log q_0$ with a fixed nonnegative smooth probability kernel
supported in $[-1/20,1/20]$ and exponentiate to obtain $q$.
The range of $\log q_0$ lies in $[-C\log(e+T_1),0]$ and the kernel
has fixed derivative norm, proving \eqref{eq:qder}. On $[0,T_1]$ we
have $q\le e^{1/10}w$. Wherever $w(u)\ge 2e^{-u}/100$, the whole
clamped kernel interval uses the unchanged values and $q\ge e^{-1/10}w$.
The remaining set carries at most $1/50$ of the mass of $w$.
This proves \eqref{eq:qmass}.

To verify \eqref{eq:masslemma}, bound $\bar q$ from above by a value
$Q$ of $q_0$ at a clamped point $b_0$ within $1/20$ of $I$, or a
limit of such values. There are two possibilities. If $Q=w(b_0)$
and $Q\ge e^{-b_0}/100$, then
\[
 \ell(c_5 d R e^{-a}Q)\le L+2b_0+C+\log(1/d).
\]
If $Q=w(T_1)$, the last-point inequality gives $Q\ge c e^{-T_1}$,
and the same bound holds with $T_1$ in place of $b_0$. In both cases
\eqref{eq:envelope} gives a lower bound $c d p_* Q$. Replacing $Q$
by $\bar q\le Q$ increases $\ell$ by at most $\log(Q/\bar q)$.
A final application of \eqref{eq:envelope} proves the assertion.
\end{proof}

\subsection{Prescribing two waves}
Put $s=s_*$ and choose $G_*>0$ by continuity so that
\[
       H(G_*)=\frac{s\log^4(e+s)}{p_*},\qquad
       M_*=p_*H(G_*),\qquad B_*(u)=M_*q(u).
\]
There is no inverse-function assumption on $H$. By doubling,
$H(y)/H(x)\le C(y/x)^\nu$ for $y\ge x>0$ and some $\nu>0$.
Using \eqref{eq:Hstar} we obtain, for some $\delta_1>0$,
\begin{equation}\label{eq:budget}
 G_*\ge c s^{1+\delta_1},\quad M_*=o(G_*),\quad
 \inf B_*\ge c\log^2(e+s),\quad
 \|(\log B_*)'\|_\infty\le C\log(e+s).
\end{equation}
For the third inequality use $1+T_1\le s$ in \eqref{eq:qder}.
Set
\[
 M=\int_0^{T_1}B_*(u)\dd u\asymp M_*,\qquad
 \varepsilon=\frac{4R}{M}.
\]
In the trapezoid of Lemma~\ref{lem:waves} take
\begin{equation}\label{eq:twowaves}
 A(x)^2=\frac{B_*(\log(1-x/2))}{2(1-x/2)},\qquad
 B_0(x)^2=1/\varepsilon\quad(0\le x\le R).
\end{equation}
The formula for $A$ is used on the \emph{entire} base $[l,R]$.
Choose positive square roots on $[0,R]$. Continue $B_0$ to the left
with a smooth cutoff supported in $x>-\varepsilon$, equal to one as
a multiplier near zero. Set $F_0(0)=e^{-G_*}$ and integrate
\eqref{eq:init}. The integral of $B_0^2$ is at most $1+R/\varepsilon$.
Changing variable to $\log(1-x/2)$ gives
$\int_l^R A^2\dd x\le\int_{-1}^{T_1+1} B_*(z)\dd z\le C M_*$.
Consequently
\[
                     |\log F_0+G_*|\le C M_* .
\]

Use \eqref{eq:compare} with error at most $e^{-2s}$.
For $\rho=1-\xi/2$, \eqref{eq:foot} gives
$\partial_u\rho=e^{u-I}$ along a positive ray. Therefore
\[
    |P^\circ|^2
      =\tfrac12 e^{-I}B_*(\log\rho)\,\partial_u\log\rho .
\]
This identity bounds the time integral of $|P^\circ|^2$ on \emph{each}
positive ray in the trapezoid by $C M_*$. It avoids a factor of $T_1$
multiplying the maximum of $B_*$. The same bound holds for $|P|^2$.
Integrate $\partial_u\log(FJ_0)=|P|^2/2-2$ and then
$\partial_u J_0=FJ_0$. Uniformly on the entire trapezoid,
\begin{equation}\label{eq:tiny}
    G=G_*+O(M_*),\qquad F+|J_0-1|\le e^{-G_*/2}
\end{equation}
for large $L$, by \eqref{eq:budget}. In particular
$H(G)\asymp H(G_*)$. On $0\le x\le R$ the identity for $\rho$ gives
$\rho/e^u=1+O(R+T_1e^{-G_*/2})$. As $\log s=O(L)$,
\eqref{eq:budget} gives $B_*(\log\rho)/B_*(u)=1+o(1)$.
The comparison fields now yield uniformly on this rectangle
\begin{equation}\label{eq:lengths}
             n^2=(1+o(1))B_*(u)/2,\qquad
             m^2=(1+o(1))e^u/\varepsilon .
\end{equation}

\subsection{A geodesic realizing the chosen distribution}
Launch the geodesic from zero with $Y(0)=\varepsilon B_*(0)$.
This is permissible since $\varepsilon B_*(0)\le CR\to0$.
Stop at $x=R$ or $u=T_1$, whichever occurs first. We claim
\begin{equation}\label{eq:trap}
           \tfrac12\le Z(u):=\frac{Y(u)}{\varepsilon B_*(u)}\le2 .
\end{equation}
While these bounds hold, $Y\le CR$ and $v=1+O(R)$.
By \eqref{eq:lengths}, $(1-v)m^2=(1+o(1))Z B_*$.
In \eqref{eq:geo} write $|Z_\pm|^2-1=|W_\pm|^2-2\langle W_\pm,e\rangle$.
The absolute contribution of the linear terms is at most
$C(n+(1-v)m)\le C\sqrt{B_*}$. The remaining bounded terms and
$(\log B_*)'$ are $o(B_*)$ by \eqref{eq:budget}. Thus
\[
          (\log Z)'=\tfrac14 B_*(u)(1-Z+o(1)).
\]
At both endpoints this derivative points strictly into the interval.
Since $Z(0)=1$, the claim follows. If the geodesic had not reached
$R$ by $T_1$, then \eqref{eq:motion} would give
$x(T_1)\ge(1-o(1))\varepsilon M/2>R$. Hence the first hitting time
$U_*$ exists. Truncate the slab there. All specified rays meet the
observer, and \eqref{eq:tiny} gives \eqref{eq:small} with integrated
twist tending to zero.

\subsection{All observation windows and the initial energy}
For $I=[a,a+d]\subset[0,U_*]$, $0<d\le1$, equations
\eqref{eq:tiny}--\eqref{eq:trap} give
\[
 \mu_-(I)\ge c d R e^{-a}\bar q,\qquad
 \int_I\frac{m_\gamma^2}{H(g)}\dd\mu_-
                 \le C d p_* \bar q,\qquad
 \bar q=\frac1d\int_Iq.
\]
Apply \eqref{eq:masslemma}. For the positive sign,
$n^2/H(g)\le C p_*q\le C$, so the lower bound
$\Omega(\ell(z))\ge\Omega(1)\min(1,z)$ suffices.
This proves \eqref{eq:test} uniformly, including windows much shorter
than the time on which the direction of a wave rotates.

At the initial section $m^2=1/\varepsilon$ throughout $[0,R]$.
With $\asymp$ constants independent of $L$, we conclude
\begin{equation}\label{eq:diverge}
 \mathcal E_D(R)\asymp
 \frac{M_*}{1+H(G_*)/D(L)}
 \asymp\min\{M_*,\,D(L)p_*\}\longrightarrow\infty .
\end{equation}
The last step uses \eqref{eq:sequence}. This proves necessity of the
tail condition and completes the proof of Theorem~\ref{thm:main}.

When $\Omega(1)>0$, local boundedness of $D$ suffices throughout.
For the upper bound, $\Bb_D<\infty$ itself gives
$D(L)\le\Bb_D e^{L-1}/\Omega(1)$. For the lower bound, the only
use of growth control on $D$ was to ensure that the sequence in
\eqref{eq:sequence} can be taken to escape compact intervals.
Local boundedness already gives this.

\section{When does the original normalization work?}\label{sec:weights}

Theorem~\ref{thm:main} also answers a question about $H$ alone.
When is the bound on $sH(s)\Omega(s)$ sufficient at $D=H$ for
\emph{every} observation weight?

\begin{cor}\label{cor:growth}
For a fixed $H$ satisfying \eqref{eq:H}, the following are equivalent.
\begin{enumerate}
\item For every $\omega$ with $\Aa_*<\infty$, the estimate holds at $D=H$.
\item $\displaystyle\sup_{L\ge1} H(L)\int_L^\infty
                         \frac{ds}{sH(s)}<\infty$.
\item There exist $a>1$ and $\lambda>1$ with
      $H(aL)\ge\lambda H(L)$ for every $L\ge1$.
\end{enumerate}
\end{cor}
\begin{proof}
The second condition suffices by $\Omega(s)\le\Aa_*/(sH(s))$.
For necessity take $\omega(s)=1/(sH(s))$. Its envelope is comparable
to $\omega$. Indeed, for $y=s+h$ the ratio
$e^h\omega(y)/\omega(s)$ is bounded below by
$c e^h/(1+h)^{1+\nu}$ by doubling. Apply Theorem~\ref{thm:main}.
If the supremum in part (2) is $K$, restriction to $[L,aL]$ gives
$H(aL)/H(L)\ge(\log a)/K$. Choose $\log a> K$.
Conversely split the integral at $a^jL$ and sum the geometric series.
\end{proof}

For a concrete failure take $a_1=16$, $a_{i+1}=a_i^{24}$ and
\[
 H(s)=\max\{1+s,\ \sup_i\min(s^3/a_i,a_i^2)\}.
\]
This example is adapted from \cite[\S97]{Long}. The function is
continuous and doubles with constant eight. It is $1+s$ on
$[a_i^2,a_i^{12}]$, so the reciprocal integral diverges. It equals
$a_i^2$ on $[a_i,a_i^2-1]$. These increasingly long multiplicative
plateaux violate part (3). In particular the single choice
$\omega(s)=1/(sH(s))$ works at $D=L$ and fails at $D=H$.
The proof identifies the exact feature of $H$ responsible for that
loss, independently of a particular realization of the plateaux.

\section{Which spike profiles can a fixed observer see?}\label{sec:spikes}

We now turn from estimates across a class of metrics to repeated
measurements in one metric. The following obstruction uses the
marking of the dual wave map. It applies even when curvature alone
does not distinguish the two endpoint spectra.

The distinction between a sharp feature in the fields and one
in the geometry arose in numerical studies of Gowdy solutions
\cite{BM93,BG,Garf,AEU}. Rendall and Weaver \cite{RW} used inversion
and the Gowdy--Ernst transformation to separate true and false
spikes. The dual potential belongs to the reduction theory for
spacelike symmetries \cite{Geroch71,Moncrief}. Lim constructed
explicit spike solutions in both the Gowdy and non-orthogonally
transitive settings \cite{LimSpike,LimOT}. We fix which Killing
field is marked when comparing profiles at different scales.

This choice matters even for a circular image in the hyperbolic
plane. For the ordinary Gowdy map, circular loops appear in
\cite[Appendix~B]{C91} and \cite{GM}. Rendall \cite[\S3]{Rendall}
identifies the associated spatially homogeneous Bianchi~VII$_0$
geometry. In \cite{YK,Short} the circle is traced by the \emph{dual}
map with nonzero twist. The equal-norm identity below concerns
that map.

\subsection{Dual coordinates and the two profiles}
In conformal quotient coordinates $(s,x)$ write the area as $r$.
The dual coordinates are $Y_d=e^{2U}$ and a local potential $Q_d$
with $(Q_{d,s},Q_{d,x})=Y_d^2(B_x,B_s)/r$. For null coordinates
$a=s+x$, $b=s-x$, use
\[
 N_i=\frac{r}{r_i}(\partial_i\log Y_d,\,\partial_iQ_d/Y_d),
 \quad i=a,b,\qquad V_d=(N_a+N_b)/2,\quad S_d=(N_a-N_b)/2.
\]
These fields are unchanged by separate increasing null
reparametrizations and by $(Q_d,Y_d)\mapsto
(\lambda Q_d+\beta,\lambda Y_d)$, $\lambda>0$. Reversing the
spatial orientation exchanges the two null directions, with a possible
sign change in the potential. We keep the marked circle generator
fixed. A new inversion of the target at each scale is excluded.

In a limiting chart of area $t$ and conjugate spatial coordinate
$\xi$, the operators for $V_d,S_d$ are $t\partial_t,t\partial_\xi$
in the indicated hyperbolic frame. In particular this holds for
$t=A(a)+C(b)$ and $\xi=A(a)-C(b)+\mathrm{const}$ with positive
derivatives. The two profiles of \cite[\S\S24,50]{Long} have
\[
              Q_d+iY_d=-1/(Z+iV_0).
\]
For the first, set $\alpha=2\sqrt2-2$,
$h=\sech(\alpha\log t)$, $w=-\alpha\tanh(\alpha\log t)$,
$X_0=c+\alpha\xi$ and take
\begin{equation}\label{eq:high}
 V_0=hX_0^2+t^2/h,\qquad
 Z=\frac{X_0^2(1-w)}{\alpha}-\frac{\alpha t^2}{2}
                           -\frac{(1-\alpha)c^2}{\alpha}.
\end{equation}
The second is
\begin{equation}\label{eq:low}
     V_0=t\cosh(\ell_0\log t),\qquad Z=\ell_0\xi .
\end{equation}
The prescribed smaller spike has $\ell_0=\sqrt2-1$ and an observer
whose spatial tip $c=\lim_{t\downarrow0}\xi(t)$ is positive.
Coordinates in \eqref{eq:low} measure the offset from the pole, so a
translation of the whole chart does not change that offset.

\begin{thm}[A restriction in the circular family]\label{thm:spike}
Suppose $r=r(s)$, $r_s>0$, with the circular dual map
\begin{equation}\label{eq:circle}
 Y_d=\frac1{\cosh\rho-\sinh\rho\cos(nx)},\qquad
 Q_d=Y_d\sinh\rho\sin(nx),\qquad \rho=\rho(s),\quad n\in\mathbb N,\ n\ge1.
\end{equation}
No smooth marked limit on a nonempty open set of the above type has
profile \eqref{eq:high}. Suppose in addition that
$F=r r_{ss}/r_s^2\ge0$ satisfies, for small $0<r_1\le r_2$,
\begin{equation}\label{eq:mean}
       \int_{r_1}^{r_2} F(r)\frac{dr}{r}
          \le C+\mu\log(r_2/r_1),\qquad 0\le\mu<1.
\end{equation}
Let one fixed causal graph have a marked smooth limit at $r=r_jt$,
$r_j\downarrow0$, on compact positive $t$-intervals, with
$F(r_jt)\to0$ locally uniformly and with profile \eqref{eq:low} for
some $\ell_0>0$. Then $|\xi(t)|\le t$ for all $t>0$. In particular
its spatial tip is zero.
\end{thm}

Here marked smooth convergence requires convergence of the normalized
dual fields on neighborhoods of the graph, in the area chart just
specified, with the observers converging on compact intervals.
Only convergence of $|S_d|$ in $C^1$ and of $(V_d)_1$ in $C^0$ along
the graph is needed in the second assertion.

\begin{proof}
The pullback of $(dY_d^2+dQ_d^2)/Y_d^2$ in \eqref{eq:circle} is
$d\rho^2+n^2\sinh^2\rho\,dx^2$. Hence $|N_a|^2-|N_b|^2=0$.
For \eqref{eq:high}, compute before inversion, a hyperbolic isometry.
The difference is $4t^2(V_{0,t}V_{0,\xi}+Z_tZ_\xi)/V_0^2$, where
\[
 V_{0,t}V_{0,\xi}+Z_tZ_\xi
       =\frac{2\alpha X_0}{t}(h^2X_0^2+t^2).
\]
Indeed $t h_t=wh$ and $t w_t=-\alpha^2h^2$. The expression cannot
vanish on an open set. This gives the first assertion, using the
null-energy test of \cite[p.~112]{Long}.

For the second set $q=r/r_s$. Since $d\log r_s/d\log r=F$,
\eqref{eq:mean} implies $q(r)\le C' r^{1-\mu}$. The conformal
coordinate $s$ has a finite limit $s_0$ at $r=0$. Moreover,
\begin{equation}\label{eq:causal}
 \frac{s(r_jt)-s_0}{q(r_jt)}
       =\int_0^1\frac{r_s(r_jt)}{r_s(r_jt z)}\dd z\longrightarrow1 .
\end{equation}
The integrand tends to one at each $z>0$ and is bounded by
$e^C z^{-\mu}$. Causality gives a limiting angle $x_\infty$ of the
fixed graph and $|x(r)-x_\infty|\le s(r)-s_0$ in a lift.

In the circular solution $A_d=|S_d|=nq|\sinh\rho|$ depends only on
area. For \eqref{eq:low}, isometry invariance gives
$A_d(r_jt)\to a(t)=\ell_0 t/V_0(t)>0$. Thus $|\sinh\rho|\to\infty$.
After passing to a subsequence the sign of $\rho$ is fixed on each
compact positive $t$-interval, with the same sign on overlapping
intervals. Write $p_d=-d\rho/d\log r$. From
\[
 \frac{d\log A_d}{d\log r}=1-F-p_d\coth\rho
\]
we obtain $p_d\operatorname{sgn}\rho\to
b(t)=1+\ell_0\tanh(\ell_0\log t)=tV_0'/V_0$.
The first target component of the normal velocity on the model graph is
\begin{equation}\label{eq:vel}
 (V_d)_1=b(t)\frac{\ell_0^2\xi(t)^2-V_0^2}
                         {\ell_0^2\xi(t)^2+V_0^2}.
\end{equation}
This derivative is taken at fixed $\xi$, before restricting to the
graph.

Choose a pole $x_{\rm ax}$ with $\cos(nx_{\rm ax})=\operatorname{sgn}\rho$.
Writing $\theta=n(x-x_{\rm ax})$, $C_\rho=\cosh\rho$ and
$S_\rho=|\sinh\rho|$, the circular reading is
\[
 (V_d)_1=-p_d\operatorname{sgn}\rho\,
              \frac{C_\rho\cos\theta-S_\rho}{C_\rho-S_\rho\cos\theta}.
\]
If the limiting angle is away from all such poles this tends to $b(t)$,
inconsistent with \eqref{eq:vel} whenever $b(t)\ne0$.
Use the pole at $x_\infty$ and put $z_j=S_\rho|\theta|$ at $r_jt$.
By \eqref{eq:causal}, $\limsup z_j\le a(t)$. Since
$C_\rho-S_\rho=1/(C_\rho+S_\rho)$ and $z_j$ is bounded,
the displayed reading divided by $b(t)\ne0$ is
$(z_j^2-1)/(z_j^2+1)+o(1)$. Comparison with \eqref{eq:vel} yields
$\ell_0|\xi(t)|/V_0\le a(t)$ by strict monotonicity on $[0,\infty)$.
This is $|\xi(t)|\le t$. Continuity covers the possible single zero
of $b$. Letting $t$ tend to zero proves the assertion.
\end{proof}

In particular the positive tip required in \cite[Theorem 50.1]{Long}
cannot occur here. The same observer at all scales is essential in \eqref{eq:causal}.
Changing its terminal angle by an amount of order $q(r_j)$ can leave
a finite offset in the comparison chart. Nor does the theorem exclude
a zero-tip spike or recurrence outside the circular class.

\section{A four-digit test for the penultimate minimum}\label{sec:gap}

We give a discrete application to observation on the two distinguished
geodesics of \cite[Theorem 99.1]{Long}. A block runs between consecutive
rising twist sections. The integer $n_i$ counts radial wall passages
in block $i$. A wall is a connection of the reduced flow and may
produce more than one curvature extremum. The question here concerns
the selected minimum of $J$ on the next-to-last wall.

For comparison, the speciality index of Baker and Campanelli
\cite{BC} has been used to read Mixmaster dynamics
\cite{CCBP,BCJ,BCGJ}. The cuts of that complex invariant in
\cite[Theorem~1]{YK} identify transitions and eras for typical radial
data. Here $J$ is the normalized intrinsic curvature of an area
slice. Our threshold concerns a particular extremum in each block.
No typicality assumption on the prescribed digits is used.

We state precisely the transfer input from \cite[pp.~451,454,458]{Long}.
For $2\le n_i\le M_0<\infty$ the construction uses
$a_i=4/(2n_i+a_{i+1})$. On the observer assigned by wall parity the
translated penultimate profiles have parameter
\begin{equation}\label{eq:address}
 \ell=3+a_{i+1}=3+2[0;d_1,d_2,\ldots],\qquad d_j=n_{i+j}.
\end{equation}
Along every subsequence with fixed physical sign and convergent
parameters, the profiles converge in $C^2$ near the selected minimum
to the corresponding ray profile below. We prove the arithmetic
statement independently. Its application to actual solutions uses
exactly this convergence.

\begin{prop}\label{prop:digits}
For the profiles \eqref{eq:address} the selected minimum is separated
uniformly from $-5$. It lies below $-5$ in precisely the four cases listed below.
\begin{equation}\label{eq:digits}
\begin{gathered}
 d_1\ge3,\qquad (d_1,d_2)=(2,2),\\
 (d_1,d_2)=(2,3),\ d_3\ge7,\qquad
 (d_1,d_2,d_3)=(2,3,6),\ d_4\le11 .
\end{gathered}
\end{equation}
Under the transfer input the same rule holds for all sufficiently late
selected penultimate minima, on the appropriate observer in each block.
\end{prop}

\begin{proof}
Use the ray formula of \cite[pp.~291,457]{Long}, with independent
variables $b,e$ until after differentiation. Put
\[
 W=e-(b-1)^2,\quad E=e+2b-1,\quad
 D_0=(e+3)(1+W)+4b,\quad N=EW .
\]
Write
\[
 J=-288N/D_0^2,\quad C=2N D_{0,b}-N_bD_0,\quad
 J_p=2ND_{0,e}-N_eD_0,\quad G_5=5D_0^2-288N .
\]
Then $J_b=288C/D_0^3$ and $J_e=288J_p/D_0^3$. Substitute
$e=\ell^2$, $b=1+\ell j$ with $j=\tanh(\ell\log t)$.
Use $\mathcal J=[-0.989,-0.980]$ and $c_0=3.8635$. The following
rational bounds certify a unique minimum in the band and locate the
threshold. All finite decimals in this proof are exact rationals.
\begin{center}
\small
\begin{tabular}{@{}lll r@{}}
\toprule
Polynomial & $\ell$ range & $j$ range & Lower bound\\
\midrule
$D_0$ & $[3,4]$ & $\mathcal J$ & $6$\\
$C_b$ & $[3,4]$ & $\mathcal J$ & $1658$\\
$-C$ & $[3,4]$ & $-0.989$ & $21$\\
$C$ & $[3,4]$ & $-0.980$ & $6$\\
$-G_5$ & $[3,c_0]$ & $-0.988$ & $1/4000$\\
$2(1-b)J_p-C$ & $[c_0,4]$ & $\mathcal J$ & $10$\\
\bottomrule
\end{tabular}
\end{center}
We use the Bernstein range bound \cite{CS,TG}. The tensor-product
basis is nonnegative and sums to one on the rectangle, so the
extreme coefficients enclose the range. We use every coefficient
without subdivision. For a monomial of degree $i$ on $[a,b']$ use at index
$k$ of degree $m$ the number
\[
 \sum_{h=0}^{\min(i,k)}
 \binom{i}{h}\frac{\binom{k}{h}}{\binom{m}{h}}
             a^{i-h}(b'-a)^h .
\]
Multiply the two numbers for each monomial, sum with its coefficient
and take the minimum over indices. The bidegrees in row order are
$(4,2),(6,3),(7,4),(7,4),(8,4),(7,6)$. The basis functions are
nonnegative and sum to one. A fixed endpoint is a degenerate interval.
The supplementary script \texttt{check\_gap.py} implements these finite
sums with exact fractions.

The first four rows give a simple root of $C$ in each fiber. The
fifth places the minimum below $-5$ for $\ell\le c_0$. The last gives
$J_p>0$ at the root on the remaining range, so the minimum there
increases strictly with $\ell$. Put
\[
 \ell_-=\frac{1982}{513},\qquad \ell_+=\frac{2067}{535},\qquad
 j_0=-0.987909,\qquad j_1=-0.987908 .
\]
Direct substitution gives $G_5(\ell_-,j_0)<-2\cdot10^{-5}$.
At $\ell_+$ the values of $C$ at $j_0,j_1$ are respectively below
$-0.009$ and above $0.023$. Moreover
$G_5(j_0)>0.0009$, $|\partial_j G_5(j_0)|<1$ and
$\partial_j^2 G_5>2\,800\,000$ on $[j_0,j_1]$, by the same coefficient
test of bidegree $(8,2)$. The tangent bound gives $G_5>0.000899$
at the root. Hence the unique threshold lies strictly in
$(\ell_-,\ell_+)$.

Finally,
\[
 \ell_-=3+2[0;2,3,6,11,2],\qquad
 \ell_+=3+2[0;2,3,6,12].
\]
Every remaining infinite tail beginning with zero lies in $(0,1/2)$.
The comparison of continued fractions reverses at alternate digits.
If the first difference from $2,3,6$ is at an odd position, a larger
digit gives a smaller radius. At the second position a smaller digit
gives a smaller radius. With all three digits equal, the fourth complete
quotient is $d_4+\theta$, $0<\theta<1/2$, and the radius increases
with that quotient. This proves \eqref{eq:digits}. The two closed
ranges $[3,\ell_-]$ and $[\ell_+,4]$ are disjoint from the threshold.
Continuity on their union gives the uniform gap. Any sequence of
failures for true minima would have a subsequence with fixed sign and
convergent radii, contradicting the transfer input.
\end{proof}

For instance, an address starting with $2,3,6,11$ and one starting
with $2,3,6,12$ give opposite answers regardless of the continuation.
This proves that three digits do not suffice across all bounded
alphabets. The exclusion of digit one in this statement is essential
to the bound on the remaining tail.

\section{Questions left by the transition constructions}\label{sec:problems}

Here we collect the questions raised explicitly by the two
constructions and related extensions suggested by their hypotheses.
These are questions relative to the specified results. We make no
claim of priority for posing them. The first two concern the distinction
between a uniform inequality and a limit in a fixed spacetime.

\begin{problem}[A single graph with finite twist]\label{p:graph}
In a fixed periodic solution smooth on each positive-area slab, does
$\int_0^{t_b}F(t,\gamma(t))\,dt/t<\infty$ on a locally absolutely
continuous causal graph imply bounded $Z_\pm$ on the strip
$|\int_{\gamma(t)}^\theta c^{-1}d\theta'|\le4t$?
\end{problem}
Under boundedness, \cite[\S\S87--88]{Long} gives uniform decay of
$F,S$ and one limiting Kasner spectrum on the strip.
Sections 89--91 there reduce a possible failure to graphs for which
$t^{-1}\int_0^t v(s)\dd s$ has both $-1$ and $1$ as limit points and
the graph energy tests fail. Here $v(s)$ denotes speed at area $s$.
One can ask first whether the borderline test $H(s)=1+s$,
$\omega(s)=s^{-2}$ suffices in one fixed solution for all causal
graphs. The counterexamples over varying slabs in
\cite[\S95]{Long} do not settle this. Theorem~\ref{thm:main} concerns
only rays meeting a horizontal timelike geodesic.

An asymptotic velocity is available in the Gowdy setting
\cite{RV}. The integrated estimates of Lott \cite{Lott20} give a
different way to measure spatial variation near zero area. Neither
type of conclusion provides the pointwise strip bound above for a
general twisted solution.

\begin{problem}[Endpoint rates and curvature]\label{p:rates}
For nonzero twist, assume the strip bound and finite graph twist.
Can the limiting velocity $V\to(a_*,0)$ attain $a_*=1$ or $-3$?
If so, which integrable rates of twist decay occur? What additional
control implies convergence of differentiated curvature components?
\end{problem}
The exponent $\log F/\log t\to(1+a_*)^2/2-2$ vanishes at these two
values \cite[p.~387]{Long}. First derivative convergence alone gives
no differentiated curvature estimate. A related issue for nearly
constant shifted null length is to quantify the obstruction of
\cite[\S92]{Long} under a scale-invariant restriction on directional
oscillation. Rapid turning in \cite[\S\S93--94]{Long} prevents a
general argument based solely on the limiting lengths.

For comparison, the velocity-dominated regime is accessible in
polarized Gowdy \cite{IM} and through the singular initial value
problem \cite{KR}. For torus symmetry see the polarized and
half-polarized constructions \cite{IK,CI,ABIL}. The stability
theorems of Ames, Beyer, Isenberg and Oliynyk \cite{ABIO,ABIO2}
impose restrictions on the background parameters. In particular
the strict inequality $|K-1|>2$ in the Kasner convention of
\cite{ABIO} does not give an endpoint theorem. A separate
geometric approach to Kasner-like regions uses crushing and
curvature hypotheses \cite{Lott}.

\begin{problem}[Prescribed histories and strength]\label{p:history}
Which discrete times, depths and signs of a homogeneous seed can be
preserved with a fixed positive lower bound for the strength at
infinitely many prescribed events, if the intervening geometry and
the clock are allowed to change?
\end{problem}
For clarity, write $\mathsf K=R_{abcd}R^{abcd}$,
$\mathsf P=({}^*R)_{abcd}R^{abcd}$ and
$\mathcal I=H_A^{-10}(d\mathsf K\wedge d\mathsf P)(U,N)$ for an
oriented horizontal orthonormal pair, $H_A=|\tr k_A|/3$.
The deformations of \cite[\S\S1--8,14--19]{Long} retain detailed
records with possibly decreasing strength. A fixed number of events
allows different data for each experiment. Small isolated changes
subject to the cone and matching hypotheses already force decay.
At $J\le-5$ the normal-preserving tensor comparison of
\cite[\S78]{Long} forces $|\mathcal I|=O(\varepsilon)$ at accuracy
$\varepsilon$. An affirmative construction must respect this local
restriction. A concrete subproblem is to regenerate the signed terms
of \cite[pp.~41--43]{Long} from constraint data at prescribed mixed
minima, with uniform control of their cancellation.

The use of a wedge of curvature gradients has a precedent in
the local cohomogeneity tests of Page and Shoom \cite{PS}.
The domain-of-dependence step for the deformation in
\cite[\S6]{Long} uses the comparison of developments in
\cite[Theorem~3.6]{GS}. A different prescription in the preprint
\cite{YKspace} varies metric jets at a finite list of events while
fixing an era field and remaining proper times. Problem~3 asks for
one lower bound on an infinite list in the torus class.

\begin{problem}[Two specified recurrent profiles]\label{p:profiles}
Does one periodic, nonzero-twist solution admit a single horizontal
timelike geodesic and scales $r_j\downarrow0$ realizing
\eqref{eq:high} with a fixed sufficiently large $c$? Separately,
can it realize \eqref{eq:low} with $\ell_0=\sqrt2-1$ and fixed
sufficiently large positive tip?
\end{problem}
Use the diagonal normalization and cone bounds of
\cite[(21.1)--(21.2),\S25]{Long}, preserving the marking.
Both models have single-event realizations on a zero-twist cover.
Theorem~\ref{thm:spike} excludes the circular mechanism for the two
specified markings under \eqref{eq:mean}. The recurrent centered
spikes of \cite[Theorem 2]{Short} have different parameters.
The strong passages of \cite[Theorem 54.1]{Long} have a different
observer limit.

Numerical simulations display recurrent and joint spike transitions
\cite{LAGP,LimN}. Chains of exact transitions and their induced
statistics are studied in \cite{HUL,HUspike}. Here convergence
includes the marking of the observer. Even when the local metric
agrees with a spike solution, a translation moving the pole relative
to the observer changes the question. This is an instance of the
dependence of spacetime limits on the choice of identifications
\cite{Geroch}.

\begin{problem}[The next rise and the intervening cost]\label{p:cost}
Which outgoing branches after cancellation of the leading spatial
slope can actually be followed to a second mark? Can the least
permitted finite cost be attained, and which higher costs occur?
\end{problem}
For pairs with diverging logarithmic separation under the corresponding
hypotheses, write $A=2\log(1+\sqrt2)$, $B_1=\log2$. Finite limit
costs of $\int F\,|d\log r|$ are restricted to $A\{3,4,\ldots\}$
for the first profile and $A\{2,3,\ldots\}$ for the second
\cite[\S\S33--36,52]{Long}. At $3A$ the remaining cost after $2A$
can formally be $A$ or split as $(A-B_1)+B_1$. The signed balances
of \cite[\S\S37--40]{Long} use information at the next mark. An
advance criterion would have to choose the relevant earlier rise and
force the cancellations without access to that later event.

\begin{problem}[Recognition and the clock]\label{p:clock}
Can the signed limits, the limiting twist ratios or the three-area
readings of \cite[\S\S38,41--43,51--53]{Long} be produced repeatedly
by periodic initial data? Can the recognition criteria be made
quantitative with explicit sampling locations and error tolerances?
How much of the clock is needed on an isolated mixed interval?
\end{problem}
In the full reference setting of \cite[\S\S44--49]{Long}, matching the
ratio of the elapsed times from $h$ to $3h$ and from $h$ to $2h$
as $h\downarrow0$ is already rigid. Restricting observations to selected
intervals changes the hypothesis. A different clock may also permit a
strong limit outside either prescribed model.

\begin{problem}[Stability and open families]\label{p:stability}
Within the $\T^2$ class, which perturbations preserve infinitely many transitions on at least
one geodesic? Can an open set in the constrained, noncircular data
space support uniform strength infinitely often? How large can the
set of such observers be?
\end{problem}
Yi-kun Li \cite[Theorems~2--3]{YK} reports two perturbation
results. Nontrivial radial data can be approximated by data with
terminal Kasner behavior along normals on arcs whose relative length
tends to one. The reverse construction starts at a specified
homogeneous Kasner branch and produces oscillations on large arcs.
Neither assertion requires every nearby datum to retain an
oscillating geodesic. The analytic branches in
\cite[\S\S66--69]{Long} also concern selected parameters.
An open-set construction in \cite{YKstable} concerns data with no
local Killing fields. Openness in that setting gives no open family
inside the symmetry class of Problem~7.

\begin{problem}[Wall itineraries]\label{p:words}
Classify separated itineraries on bounded alphabets containing one
and integers above two. Which unbounded counts and which passages
with competing walls admit an analogous description? For the
two-wall cycle, what uniqueness and regularity hold for the
surviving center as transverse initial data vary?
\end{problem}
There are useful precedents in spatially homogeneous dynamics.
Attraction to the Mixmaster set \cite{RingIX,HU,Brehm} and shadowing
a prescribed chain are different questions. Periodic chains were
studied in \cite{LHWG,Buchner}, with a magnetic analogue in
\cite{LRT}. Aperiodic chains and quantitative realization results
appear in \cite{Beguin,RT,BD}. Competition between growing modes is
also important in exceptional Bianchi models \cite{LU}.

In the classical era description, digits count epochs. For the
statistical problem see \cite{KLKSS,DL} and the Bianchi~IX preprint
\cite{YKera}. Prescribed era sequences also occur in a construction
without local symmetries \cite{YKpres}. Our digits count walls
between successive twists. A prescription of era lengths would
have to be converted into this record, with control of the gaps,
before it could answer Problem~8.

All bounded counts $\ge2$ are realized in \cite[\S99]{Long}.
For digits one and two the separated criterion in
\cite[Theorem 102.1]{Long} bounds each alternating length starting
at $s$ by a common multiple of $Q_s^2$, with
$Q_{-1}=0$, $Q_0=1$, $Q_{i+1}=n_iQ_i+Q_{i-1}$.
The same binary
criterion and the construction of a single orbit for each admissible
sequence appear in
\cite{Forbidden}. The obstruction in \cite[\S100]{Long} already rules out free insertion
of a single wall. Proposition~\ref{prop:digits} decides a depth
threshold within the first class. It does not classify trajectories
outside that class.

\begin{problem}[Observers and markings]\label{p:observer}
For the two-wall cycle, classify all pointed limits along approaches
to an exceptional angle, including the actual geodesic tangent where
it has a limit. Which marked limits persist for nonzero torus
momenta? Can the transition count be made exhaustive with an
intrinsic selection rule?
\end{problem}
The general causal-curve conclusion of \cite[Theorem 1(4)]{Short}
marks the normal. Its proper-time count is for the two selected
families on the distinguished geodesic. Compare the different
observers, offset distributions and marked normal tubes in
\cite[\S\S59--60,70--77]{Long}. Recovering a word or an endpoint
uniformly with noisy proper-time or affine-time readings, including
the near-axis regime, is stronger than asymptotic recovery on fixed
off-axis curves \cite[\S\S72--75,79--85]{Long}.

The counting theorem in \cite[Theorem~1]{YK} uses cuts of a Weyl
invariant for almost every choice of radial parameters. It includes
estimates on closed arcs away from the poles. A specified periodic
itinerary carries no such almost-everywhere guarantee. Translation
of affine or proper-time observations also requires tracking the
geodesic momenta. Compare the affine estimates and the statement
on almost every horizontal null ray in \cite{YLG}.

\begin{problem}[Minimal curvature data]\label{p:three}
Do three fixed local curvature scalars have joint differential of rank
two everywhere on every sufficiently late slice of the solution in
\cite[Theorem 54.1]{Long}? Can a corresponding all-slice test be
proved for the two-wall cycle using algebraic Weyl invariants with a chosen orientation?
\end{problem}
In the former example four scalars work, namely $\mathsf K,\mathsf P$,
$Z=g^{-1}(d\mathsf K,d\mathsf P)$ and
$B_P=g^{-1}(d\mathsf P,d\mathsf P)$. The particular replacement
$Z+\delta B_P$ loses rank in the cone for fixed sufficiently small $\delta$
\cite[Appendix D, pp.~495--498]{Long}. In the latter example the
rank theorem covers transition intervals \cite[Theorem 1]{Short}.
A measurement rule using only signs on one curve
\cite[Appendix E]{Long} addresses a different issue.

There is now a useful bound on the exceptional set. For one
winding, \cite[Theorem~1]{YK} states that the real and imaginary
parts of the quadratic Weyl trace have independent spacetime
differentials except at most six quotient points on each slice.
The same paper constructs coordinates from the Weyl matrix in a
marked normal frame. To answer Problem~10 with unmarked scalar
invariants one still needs control at the possible exceptional points.

\begin{problem}[The singular boundary]\label{p:boundary}
Does the two-wall development admit any past extension with a
continuous nondegenerate Lorentzian metric? Which nonradial
perturbations retain uniform divergence of the curvature pair
on all sufficiently late slices?
\end{problem}
The restriction to nonradial perturbations in the second question
is important. The sequence of complete slices in
\cite[Theorem~2]{Short} suffices for a past $C^2$ obstruction.
For the radial family, \cite[Theorem~1, (1.7)]{YK} states
a stronger all-slice estimate for nontrivial radial motion. To see why it applies, write
$R$ for the orbit area variable and use the notation of
\cite[\S2.2]{Short} for the radial variables $(\rho,a,c,z)$.
With one winding, the density $n_{\rm L}$ and the momentum $p_{\rm L}$
of \cite[(3.1)--(3.4)]{YK} satisfy
\[
 T_{\rm L}=-\log R,\qquad s_{\rm L}=\rho,\qquad
 n_{\rm L}=R/c,\qquad p_{\rm L}=n_{\rm L}a,\qquad
 \varphi_{\rm L}=n_{\rm L}^2z^2 .
\]
Indeed, $dT_{\rm L}=n_{\rm L}\,d\lambda_{\rm L}$ turns
$n_{\rm L}'=-\varphi_{\rm L}/2$ into
$d\log c/dT_{\rm L}=-1+z^2/2$. Differentiating
$p_{\rm L}/n_{\rm L}$ gives the radial acceleration of
\cite{Short}. The angular map is \eqref{eq:circle}. Additional
windings repeat a fundamental cell for this pointwise estimate.
Here $c$ is the optical speed in logarithmic area time in
\cite{Short}, so it corresponds to $tc$ in Section~\ref{sec:statement}.
For the electric and magnetic parts $E$ and $B$ of Weyl,
put $W=E+iB$. The identity in
\cite[p.~4]{YK} gives
\[
 (\mathsf K^2+\mathsf P^2)^{1/2}=8|\tr W^2|.
\]
Thus the stated estimate implies a uniform lower bound of order
$R^{-6}|\log R|^2$ for this norm. Winding of $\tr W^2$ around
zero forces $\mathsf K$ itself to vanish somewhere on each slice.

Extension questions involve another distinction. Dafermos and Rendall
\cite{DR} treat the expanding end, while Ringstr\"om \cite{RSCC}
proves strong cosmic censorship for generic $T^3$-Gowdy data. For smooth periodic nonzero-twist vacuum data on $\T^3$,
excluding flat Kasner, Yangcheng Li \cite{YLC,YLS} reports
$C^2$ inextendibility and exclusion of continuous nondegenerate
extensions with metric coefficients in $W^{1,4}_{\rm loc}$.
The concentration condition for a locally square-integrable
connection in \cite{YLS} is necessary. It does not by itself decide the continuous
case asked here. For continuous obstructions in Kasner and under
specified asymptotically Kasner-like hypotheses see
\cite{Miethke,Tanaka}. Those hypotheses require a separate check
in an oscillatory geometry. The embedding restrictions in
\cite[\S\S62--63,79]{Long} likewise depend on the chosen solution
and regularity class.

\par\penalty-350\relax
\clearpage
\section{Tilt, weighted occupation and the scope of the tests}\label{sec:further}

Two further questions concern a different limiting equation and an
exceptional set in an averaging theorem. We keep their numbering
separate from the two spike profiles of Problem~\ref{p:profiles}.

\begin{problem}[A recurrent tilted limit]\label{p:tilt}
Can a tilted solution of the limiting equations in
\cite[\S20, pp.~73--74]{Long}, with nonzero limiting twist, be obtained
at infinitely many scales of a single periodic vacuum solution?
More specifically, can one keep the horizontal timelike geodesic
fixed and center at a sequence of areas decreasing to zero, with
smooth convergence on compact subsets in the normalization of
\cite[\S\S20--21]{Long}? Which tilts are attainable?
\end{problem}

For each $\sigma>1$ the construction takes
$0<\ell<\min(1,\sigma-1)$. Both limiting diagonal speeds are
$1+\ell$. A nondegenerate minimum of $J$ can occur where
$d\mathsf K\wedge d\mathsf P\ne0$. Neither a prescribed depth below
$-4$ nor prescribed end spectra enter this statement. The power
$(1+\ell)^2/2-2$ approaches $-3/2$ from above. This is a calculation
on the model. Passing to one solution at infinitely many scales is
left open in \cite[\S21, p.~81]{Long}. The two profiles in
Problem~\ref{p:profiles} have zero limiting twist.

\begin{problem}[Exceptional powers in an occupation law]\label{p:powers}
In the axial endpoint class of \cite[\S83, pp.~366--368]{Long},
does $R_3(\beta)=R_5(\beta)$ hold for any real $\beta>0$? If it
does, can one choose a single word for which the normalized weighted
occupation has a nondegenerate interval of limit points for every
positive power on every nonexceptional geodesic ending on an axis?
\end{problem}

This question comes from the qualification in the occupation theorem.
In the notation of that theorem let $y=-\log R$, let $n$ be the
unit normal to the area slices and put
\[
 dT=H_A |g(n,d\gamma)|,\qquad
 B_\beta(Y)=\int_{y_0}^Y {\bf1}_{\{J<-5\}}|\mathcal I|^\beta\,dT .
\]
Write $b_{\beta,p}^{(m)}$ for the integral in the ideal axial
interval of parity $p$ for the constant letter $m$. With
$\alpha_m=\sqrt{m^2+4}-m$ the two comparison values are
\[
 R_m(\beta)=\frac{b_{\beta,0}^{(m)}+b_{\beta,1}^{(m)}}
 {2\log(4/\alpha_m^2)},\qquad m\in\{3,5\}.
\]
For alternating runs of threes and fives of lengths $2^{2^k}$,
$k\ge1$, the cluster set of $B_\beta(Y)/\log T(Y)$ is the closed
interval with these endpoints. The difference extends holomorphically
to $\Re\beta>0$ and is positive for small positive $\beta$ by
\cite[\S83]{Long}. Its positive zeros are therefore isolated.
Theorem~\ref{thm:exception} below decides their existence and number. The exceptional horizontal
axes give $B_\beta=0$, and off-axis positive-power integrals converge.
The unweighted statistic uses weight one even at a zero of $\mathcal I$.

\subsection{Which hypotheses still require a construction?}
Some distinctions within Problems~\ref{p:graph}--\ref{p:boundary}
affect the meaning of a positive answer.

\paragraph{Initial data and return.}
In Problem~\ref{p:history} a finite perturbation need not prescribe
the final Kasner state. A signed integral test needs constraint data
that give the required signs repeatedly, and the selected peak must
be located relative to the prescribed $J$ minimum. Passing from
$(H_A h)^{10}\mathcal I$ to $\mathcal I$ also requires control of
the scale. Retuning a pole separately for each experiment cannot
establish persistence for one transform
\cite[\S\S11,13,15--19]{Long}.
For Problem~\ref{p:cost}, keeping the offset at the first return
bounded away from zero and infinity requires exponentially accurate
pole placement \cite[\S26, pp.~99--100]{Long}. Establishing that
accuracy from the preceding rise, proving a lower bound after the
leading cancellation, and locating the earliest two extrema remain
separate tasks. The matching calculation uses a subsequent mark
\cite[\S\S33--41]{Long}. Replacing the finite-scale speed $n_j$
by its limit $m$ in that calculation requires control of
$G|n_j-m|$, with $G$ the intervening length \cite[p.~157]{Long}.

\paragraph{One center versus three areas.}
For Problem~\ref{p:clock} there is also a one-center test
\cite[\S51, pp.~205--206]{Long}. Under the single-solution cone
hypotheses there, take $h_j\downarrow0$ with $F(h_j,h_j)\to0$
and bound the incoming speeds of extracted limits by two.
Writing $V_d=(N_a+N_b)/2$ and $S_d=(N_a-N_b)/2$, one needs
\[
 |V_d|\to1,\qquad |S_d|\to\sqrt2-1,\qquad
 (V_d)_1\to v_*\in(1-\delta,1)
\]
for sufficiently small fixed $\delta>0$. Can these conditions
be realized together in one periodic solution with nonzero twist?
The direction carries information absent from the two norms.
The three-area test of \cite[\S53]{Long} also uses an incoming
bound. For the finite-sample test in \cite[\S43, pp.~172--175]{Long},
some sufficiently large number of distinct samples in a sufficiently
short interval works even for equidistant samples. Effective counts,
window lengths and uniform tolerances require separate estimates.
An incoming bound of three allows the test there. A global diagonal
bound of three excludes the mark, which forces any global bound
to be at least $2+2\sqrt2$ \cite[p.~175]{Long}.
The quadratic comparison in \cite[\S42]{Long} does not by itself
supply such counts at arbitrary higher order.

\paragraph{Families, clocks and curvature.}
In Problem~\ref{p:stability} one can ask separately about smoothness
of the endpoint map across zero limiting momentum
\cite[\S59]{Long}, survival of the expanding-direction gap beyond
the radial family \cite[\S65]{Long}, and uniqueness or regular
parameter dependence for the bounded alphabets of \cite[\S99]{Long}.
Analytic dependence on the positive branch of \cite[\S66]{Long}
does not settle all three. The word test in \cite[\S102]{Long}
gives a fixed observer with infinitely many strong minima for its
specified recurrent binary data. Exhausting all the valleys requires
more information. In Problem~\ref{p:observer}, a rule for affine
samples on axial rays, an acceleration test for a particular alphabet
and a sign test without a uniform duration have different domains
\cite[\S\S82,84--85 and Appendix E]{Long}. Even a unique upward
crossing in each selected window need not count crossings in the gaps
\cite[Corollary 27]{Short}.

For Problem~\ref{p:three} an orientation restriction is decisive.
The isometry at an exceptional angle acts by $-{\rm Id}$ on the
spatial tangent space \cite[p.~51]{Short}. If a curvature scalar
$S$ is orientation independent, then $dS(v)=dS(-v)=0$ for each
spatial $v$ there. Any collection of such differentials has rank at
most one. A test allowing a pseudoscalar avoids this particular
obstruction. The other obstruction, in \cite[Appendix D]{Long},
concerns a specified family of triples.

\subsection{Two consequences for observer data}\label{sec:two}
We first answer the angular part of Problem~\ref{p:observer} for
locally absolutely continuous causal curves in the two-wall example.
We then give a sufficient condition for recovery after errors in
storage in the different example of \cite[\S85]{Long}.

\begin{prop}[Prescribing angular limits]\label{prop:angular}
Fix an exceptional angle $\alpha$ and one sign of the matching
centers in \cite[\S7.3, (7.11)]{Short}. Write $c(\tau)$ for the
angular speed of quotient null rays in $\tau=-\log R$. Pass to
centers $t_j$ with $t_{j+1}-t_j\to\infty$. For any sequence of
locally absolutely continuous functions $X_j:\R\to\R$ satisfying
\[
 |X_j(s)|\le e^{-s},\qquad |X'_j(s)|\le e^{-s}\quad\text{a.e.},
\]
there is one horizontal locally absolutely continuous curve,
timelike almost everywhere, ending at angle $\alpha$, such that
for every $S>0$,
\[
 \sup_{|s|\le S}
 \left|\frac{\theta(t_j+s)-\alpha}{c(t_j)}-X_j(s)\right|\longrightarrow0 .
\]
Thus the two bounds characterize attainable angular subsequential
limits in this curve class. A single curve can have different limits.
\end{prop}

\begin{proof}
Set $f_j(v)=c(t_j+v)/c(t_j)$. By the estimates proving
\cite[(7.11), p.~60]{Short}, $f_j\to e^{-v}$ locally uniformly
and $\int_{-S}^\infty f_j(v)\,dv\to e^S$. Positivity and integration
of $\min(f_j,e^{-v})$ give convergence in $L^1([-S,\infty))$.
Choose $L_j\to\infty$ so that the closed intervals of radii $L_j$
about the $t_j$ are disjoint. On them prescribe
\[
 u(t_j+v)=(1-1/(j+1))e^v X'_j(v),\qquad |v|\le L_j ,
\]
and put $u=0$ elsewhere. Define a real lift of the angle by
$\theta(\tau)=\alpha-\int_\tau^\infty c(w)u(w)\,dw$.
The integral converges and $|\theta'|<c$ almost everywhere. The
horizontal lift, obtained by setting the two connection forms to
zero on the tangent, is timelike almost everywhere. The lift is
defined on each compact time interval by integration. Since
$X_j(s)=-\int_s^\infty X'_j(v)\,dv$, the error for $L_j>S$ is at most
\[
 \|f_j-e^{-v}\|_{L^1([-S,\infty))}
       +\frac{e^S}{j+1}+2e^{-L_j}.
\]
Indeed, first replace $f_j$ by $e^{-v}$ against $u$, then split at
$L_j$. This proves sufficiency. Necessity follows from the same
null-speed bound and the tail integral, as in \cite[(7.11)]{Short}.
Alternating $X_j=0$ and $X_j=e^{-s}$ gives the last assertion.
\end{proof}

This construction prescribes velocities on disjoint windows.
A geodesic must solve its equation between and within the windows.
The proposition concerns only the angular coordinate.

\begin{prop}[Errors after thresholding]\label{prop:storage}
Assume the hypotheses and the interval estimates of
\cite[\S85, pp.~373--376]{Long}. Use either sensor, the grid
$h=.001$ in $y$, the point or cell-mean rule, additive errors at
most $.0001$ and threshold $1/5$ of that section. Suppose that,
eventually, at most one of any three consecutive stored bits has
been flipped. The corrupted record still determines whether there
are infinitely many strong deep minima. In the affirmative case it
determines the ordered tail of the word and its effective block
parities up to the unknown starting index.
\end{prop}

\begin{proof}
Replace each bit by the majority in its centered triple of received
bits, using all triples of the original received record. If the
three uncorrupted bits agree, the output is their common value.
In particular a zero tail remains eventually zero after this step.

In the other case use the matching intervals $(l,r)$ of
\cite[\S85]{Long}. Their lengths exceed $.3$ and their successive
gaps tend to infinity. Before storage errors every cell contained in
$[l+\delta,r-\delta]$ is marked, and a marked cell must meet an
outer interval $[l-\delta,r+\delta]$, where $\delta=.0006$.
The majority output has these properties with $\delta'=\delta+h$.
For the inner inclusion all three cells are inside the original
inner interval. For the outer inclusion at least one of the three
cells had a true one, hence the central cell is within $h$ of an
original outer interval.

Join successive output ones across at most six blanks. The forced
inner string is nonempty. Each uncertain edge strip has length at
most $2(\delta'+h)=.0052$, too short to contain six full blank
cells. The diverging gaps preclude joins between distinct late
intervals. Measuring from the first left edge to the last right edge
therefore incurs error at most $\delta'+h$ at each end. The ten
length ranges in \cite[p.~375]{Long} are separated by at least
$.011700$. The total error $.0052$ is less than half this separation.
Consequently exactly one range is compatible with each measured
length. Each range gives the wall label and next letter. Cutting
after labels $1$ or $3$ and dropping the initial incomplete block
now gives the asserted decoding by \cite[\S85]{Long}.
\end{proof}

The argument recovers the labels. It need not correct the individual
bits near an edge. The optimal admissible error pattern remains to
be determined.

\section{One exceptional power and a word with none}\label{sec:power}

For Problem~\ref{p:powers} the distinction between the original
word and the underlying family matters. The two constant words have
the same occupation rate at exactly one positive power. A period-two word gives
a different rate at that power.

\begin{thm}\label{thm:exception}
Use the axial model and occupation formula of
\cite[\S\S67--68,82--83]{Long}.
\begin{enumerate}
\item The equation $R_3(\beta)=R_5(\beta)$ has exactly one positive
solution $\beta_*$. It is simple and $11<\beta_*<13$.
For the alternating constant runs of \cite[\S83]{Long},
$B_{\beta_*}(Y)/\log T(Y)$ converges at every nonexceptional
axial endpoint.
\item In the same realization theorem there is a single word for
which, on every nonexceptional causal geodesic with an axial endpoint,
$B_\beta(Y)/\log T(Y)$ has a nondegenerate compact interval of limit
points for every real $\beta>0$. The conclusion at $\beta=0$ holds on
all nonexceptional causal geodesics.
\end{enumerate}
\end{thm}

Long concatenations of periodic records have a natural place in
the study of nonconvergent averages. Barreira and Schmeling
\cite{BSirreg} studied simultaneous failure of several limiting
quantities. Pfister and Sullivan \cite{PSsat} treated saturated
sets. For topological pressure of irregular sets under specification
and for joint irregularity see Thompson \cite{DTirr} and Tian
\cite{TianIrr}. Here the observable is a ratio of two sums. The
numerator depends on a real power and on the effective parity.
The task is to separate these ratios by explicit periodic records
and verify the comparison on the vacuum geodesics.

The numerical inequalities below concern six ideal rays. The passage
from these rays to a spacetime uses the realization and summable
comparison estimates of \cite{Long}. We state the inputs explicitly
to separate them from the arithmetic.

\subsection{The six integrals}
For an address $a$ write $d(a)=\log(4/a^2)$. If the next address
is $a$ and the effective parity is $r\in\{0,1\}$, the relevant
radius is $\ell=1+2r+a$. In the coordinates of
\cite[\S82, p.~364]{Long} define
\begin{align*}
 e&=\ell^2,\quad b=1+\ell j,\quad \lambda=e-1,\quad W=e(1-j^2),\\
 B&=1+W,\quad E=e+2b-1,\quad D=(e+3)B+4b,\\
 G&=5D^2-288EW,\qquad
 \rho=\frac{D}{12\ell B(1-j^2)} .
\end{align*}
The two roots $j_-<j_+$ of $G$ in $(-1,1)$ delimit the deep
interval and $dT=\rho\,|dj|$. To record the strength on the
\emph{whole} interval let $u=1-i\sqrt W$ and put
\begin{align*}
 Q&=\tfrac14\lambda^2(\lambda+4)u^2+3b\lambda^2u+12E^2,\\
 L&=4\big((e+3+4b)Q-WQ_b\big),\qquad M=4(6Q-uQ_u),\\
 P&=\Re(uL\overline M),\qquad
 S=\frac{3^{10}4^8\sqrt W\, B^7|P|}{D^{10}} .
\end{align*}
Here $Q_b$ holds $e,u$ fixed. Indeed the determinant in central
units has magnitude $\sqrt W|P|/(16B^3)$ by the row operation of
\cite[pp.~228--229, \S68]{Long}. Dividing by $(D/(12B))^{10}$
gives $S=|\mathcal I|$. This computation uses no critical-point
equation for $j$.

Fix $C=22\,200\,000$ and write
\[
 M_\ell(\beta)=\int_{j_-}^{j_+}(S/C)^\beta\rho\,dj,\quad
 F_m(\beta)=\frac{M_{1+\alpha_m}(\beta)+M_{3+\alpha_m}(\beta)}
                  {2d(\alpha_m)}=C^{-\beta} R_m(\beta).
\]
For a period with letters three and five, the two addresses are
\[
 x=\frac{\sqrt{285}-15}{3},\qquad z=\frac{\sqrt{285}-15}{5}.
\]
Indeed $x=4/(6+z)$ and $z=4/(10+x)$. In the phase in which $x$
is the next address at even effective parity the scaled rate is
\[
 F_{\rm mix}(\beta)=
 \frac{M_{1+x}(\beta)+M_{3+z}(\beta)}{d(x)+d(z)} .
\]
Only this phase is needed for the comparison.

\begin{lem}[Rational enclosures]\label{lem:cert}
Write $\Delta_m(k)=F_m(k+1)-F_m(k)$. On the two rays for $F_3$
and the two for $F_{\rm mix}$ one has $0<S/C<1$. The following
bounds hold.
\[
\begin{array}{lr}
\toprule
\text{Quantity} & \text{Enclosure or one-sided bound}\\
\midrule
10^6\min_{0\le k\le9,\ k\in\mathbb Z}
 \big(F_3(k+1)-\max\{F_5(k),F_5(k+1)\}\big)&>930\\
10^6(F_3(11)-F_5(11))&>306\\
10^6(F_3(13)-F_5(13))&<-239\\
10^6\Delta_3(22)&[-509,-451]\\
10^6\Delta_5(9)&[-304,-253]\\
10^6\Delta_5(21)&[54,107]\\
10^6 F_3(13)&>23453\\
10^6 F_{\rm mix}(11)&<19159\\
\bottomrule
\end{array}
\]
\end{lem}

\begin{proof}
We give the finite interval computation in detail. The accompanying
file \texttt{check\_power.py} implements the following rules with
integers. All decimal bounds are rational. Endpoints are multiples
of $1/K$ with $K=10^{12}2^{20}$. Round lower endpoints down and
upper endpoints up after each operation. For a square root at an
endpoint $a/K$ use $\lfloor\sqrt{aK}\rfloor/K$ and its successor.
For $d(a)$ sum the first 80 terms of $4\operatorname{arctanh} w$,
$w=(2-a)/(2+a)$, adding the interval $[0,4w^{161}/(1-w^2)]$
using the upper bound at the right endpoint.

The entries $h$ in the two root columns denote brackets
$10^{-8}[h,h+1]$. Direct evaluation of $G$ gives opposite signs at
the bracket ends, positive outside and negative inside the deep
interval. The last column records upper bounds from the subdivision below.
\[
\begin{array}{crrr}
\toprule
\ell & j_- & j_+ & S/C\\
\midrule
1+\alpha_3&24063173&64746949&.995\\
3+\alpha_3&-99221457&-97674915&.505\\
1+\alpha_5&14824362&53858898&1.023\\
3+\alpha_5&-99267024&-96944815&.691\\
1+x&26126601&65252600&.983\\
3+z&-99267310&-96915415&.698\\
\bottomrule
\end{array}
\]
For an independent count of the roots set $v=(1+j)/(1-j)>0$.
Write $a=e+7-4\ell$, $b_0=2(e+3)(1+2e)+8$ and $c=e+7+4\ell$.
Then $(1+v)^4G$ is the polynomial
\[
 5(a+b_0v+cv^2)^2-1152ev\big((\ell-1)^2+(\ell+1)^2v\big)(1+v)
 =\sum_{i=0}^4 c_i v^i .
\]
Here $c_0,c_4>0$. On $[1.37,1.39]$ and $[1.60,1.63]$ separate
interval substitutions give $c_1>1097$, $c_2>2202$. Descartes'
rule bounds the number of positive roots by two. On $[3.37,3.63]$
one gets $c_2>1943824$, $|c_3|<106079$, $c_4>5067$.
Thus $8c_2c_4>3c_3^2$, so the second derivative is positive.
The six radii lie in these ranges. Hence the two sign changes
in each row give exactly two simple roots.

Let $A_-,A_+$ be the two brackets. Set $N=4096$.
For $i=0,\ldots,N-1$ take the interval from the lower endpoint
of $((N-i)A_-+i A_+)/N$ to the upper endpoint of
$((N-i-1)A_-+(i+1)A_+)/N$. Evaluate the displayed formulas on
this interval, representing a complex number by its two real
coefficients in $1,i\sqrt W$ with $i$ here the imaginary unit.
In particular, if $L=l_0+i\sqrt W l_1$ and $M=m_0+i\sqrt W m_1$,
then $P=(l_0+Wl_1)m_0+W(l_1-l_0)m_1$. All tested denominators
and the lower endpoints of $|P|$ are positive.

With $t=S/C$ sum enclosures of $\rho t^k$ for $0\le k\le13$,
and of $\rho t^k(t-1)$ for $k=9,21,22$ on the constant rays.
For the mixed rate only $k=11$ is needed. Multiply each sum by
$(A_+-A_-)/N$ and divide the paired sums by the indicated growth
denominators. These operations give the bounds in the lemma.
Each summand encloses the integrand on the full corresponding
subinterval, including uncertainty in both roots.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exception}]
Each scaled rate is convex as an integral of exponentials and is
differentiable for positive powers. The lemma makes $F_3$ and
$F_{\rm mix}$ strictly decreasing. For $k=0,\ldots,9$ and
$\beta\in[k,k+1]$ we have
\[
 F_3(\beta)\ge F_3(k+1)>
 \max\{F_5(k),F_5(k+1)\}\ge F_5(\beta).
\]
On $[10,22]$, convexity gives
\[
 F_3'(\beta)\le\Delta_3(22)<\Delta_5(9)\le F_5'(\beta).
\]
For $\beta\ge22$ we have $F_5'(\beta)\ge\Delta_5(21)>0$.
The signs at 11 and 13 now give the unique simple crossing.
The cluster interval of \cite[\S83]{Long} collapses there to a
single point, which proves convergence for the original runs.
Moreover
\[
 F_{\rm mix}(\beta_*)\le F_{\rm mix}(11)
 < F_3(13)\le F_3(\beta_*).
\]

For the new word take successive runs of lengths $2^{2^k}$,
$k=1,2,\ldots$, cycling through prefixes of
\[
 3^\infty,\qquad 5^\infty,\qquad (35)^\infty,\qquad(53)^\infty .
\]
Realize the word once by \cite[\S67]{Long}. All lengths are even.
At the axis where a run starts at even effective parity, the
periodic model for $53$ has radii $1+x$ and $3+z$ because the
radius uses the next address. At the other axis the run of $35$
gives the same pair. Thus both axes see $F_{\rm mix}$. The other phase may give an additional limit.
To justify the replacement by periodic rates, if $h$ letters of a
run remain, the future address differs from the periodic address by
$O(9^{-h})$ by contraction of $a\mapsto4/(2m+a)$, $m=3,5$.
For the next address one loses one letter. The growth increments are
Lipschitz. For each fixed $\beta>0$ the model integrals are
H\"older with exponent $\min(1,\beta)$ by smooth dependence and
simple endpoints \cite[\S\S82--83]{Long}. At zero power use the
duration estimates. The sum of the replacement errors on any part
of a run is thus $O_\beta(1)$, including an incomplete period.

By the summable comparison and $\log T=D_N+O(1)$ in
\cite[\S83]{Long}, where $D_N$ is the sum of growth increments
through the completed blocks, each run end gives its periodic rate
in the limit. Indeed the run length dominates the sum of preceding
lengths. At any cutoff the ratio is a convex combination of the
rates up to $o(1)$, since the number of runs is sublinear in the
block count. Continuity in the cutoff fills the interval between
the smallest and largest rates. Undoing the common scale factor
$C^{-\beta}$ preserves strict comparisons. The constants separate
all positive powers except $\beta_*$, where the mixed phase
separates them. At zero power the constant rates already differ
in both endpoint classes by \cite[p.~368]{Long}. No choice of
word or spacetime depends on $\beta$ or on the observer.
\end{proof}

\section*{Conclusion}
The observation problem has two distinct scales. The geodesic
equation controls the accumulation of moderate readings, while a
second wave can maintain a large discrepancy between initial energy
and observed energy when the twist is extremely small. The reciprocal
tail in Corollary~\ref{cor:optimal} measures exactly this remaining
freedom. In a single circular spacetime the fixed endpoint of an
observer imposes another constraint, expressed by
\eqref{eq:causal}. For an alphabet containing both one and integers
larger than two, the remaining realization problem asks which
infinite records of walls between twists can occur along a single
separated orbit.

For the weighted occupation law a different issue arises. Two
periodic rates can coincide even when their unweighted durations
differ. The two phases of a third period remove the exceptional
power for both axial endpoint classes.

\section*{Acknowledgments}
The authors were partially supported by the National Natural Science
Foundation of China (NSFC, Grant No.~12571234) and by the Fundamental
Research Funds for the Central \mbox{Universities} of HUST (Grant No.~2025BRSXA001).

\section*{Use of AI}
We conducted this research through a series of exchanges with Codex (OpenAI).
Codex played a major role in analyzing the two source manuscripts,
exploring mathematical ideas, formulating the results, developing the
proofs, and writing and running the programs used to check the
calculations. It also helped us search the literature and verify
bibliographic details. Most of this paper, including a substantial
part of the mathematical arguments, was drafted with its assistance.

We will not submit this paper until we have checked the proofs and
computations and fully understand every part of the manuscript,
including the hypotheses and conclusions of each theorem. We may
then rewrite the paper in our own words. We take full responsibility
for the entire work.
\enlargethispage{\baselineskip}


\begin{thebibliography}{100}
\setlength{\itemsep}{0pt}
\interlinepenalty=10000
\rightskip=0pt plus 1.2em

\bibitem{Gowdy}
R.~H. Gowdy, \emph{Vacuum spacetimes with two-parameter spacelike isometry groups and compact invariant hypersurfaces: topologies and boundary conditions}, Ann. Physics \textbf{83} (1974), 203--241. \href{https://doi.org/10.1016/0003-4916(74)90384-4}{DOI}.

\bibitem{C90}
P.~T. Chru\'sciel, \emph{On space-times with $U(1)\times U(1)$ symmetric compact Cauchy surfaces}, Ann. Physics \textbf{202} (1990), 100--150. \href{https://doi.org/10.1016/0003-4916(90)90341-K}{DOI}.

\bibitem{Mon81}
V. Moncrief, \emph{Global properties of Gowdy spacetimes with $T^3\times\mathbb R$ topology}, Ann. Physics \textbf{132} (1981), 87--107. \href{https://doi.org/10.1016/0003-4916(81)90270-0}{DOI}.

\bibitem{BCIM}
B.~K. Berger, P.~T. Chru\'sciel, J. Isenberg and V. Moncrief, \emph{Global foliations of vacuum spacetimes with $T^2$ isometry}, Ann. Physics \textbf{260} (1997), 117--148. \href{https://doi.org/10.1006/aphy.1997.5707}{DOI}.

\bibitem{IW}
J. Isenberg and M. Weaver, \emph{On the area of the symmetry orbits in $T^2$ symmetric spacetimes}, Class. Quantum Grav. \textbf{20} (2003), 3783--3796. \href{https://doi.org/10.1088/0264-9381/20/16/316}{DOI}.

\bibitem{LS1}
P.~G. LeFloch and J. Smulevici, \emph{Weakly regular $T^2$-symmetric spacetimes. The global geometry of future Cauchy developments}, J. Eur. Math. Soc. \textbf{17} (2015), 1229--1292. \href{https://doi.org/10.4171/jems/530}{DOI}.

\bibitem{LS2}
P.~G. LeFloch and J. Smulevici, \emph{Weakly regular $T^2$-symmetric spacetimes. The future causal geometry of Gowdy spacetimes}, J. Differential Equations \textbf{260} (2016), 1496--1521. \href{https://doi.org/10.1016/j.jde.2015.09.029}{DOI}.

\bibitem{LLBV}
B. Le Floch and P.~G. LeFloch, \emph{Finite-energy spacetimes with torus symmetry. Cauchy stability of Einstein--Euler and Einstein--Navier--Stokes areal flows}, preprint (2026). \href{https://arxiv.org/abs/2608.31171}{arXiv:2608.31171}.

\bibitem{BL}
F. Beyer and P.~G. LeFloch, \emph{Second-order hyperbolic Fuchsian systems: asymptotic behavior of geodesics in Gowdy spacetimes}, Phys. Rev. D \textbf{84} (2011), 084036. \href{https://doi.org/10.1103/physrevd.84.084036}{DOI}.

\bibitem{RWm}
H. Ringstr\"om, \emph{On a wave map equation arising in general relativity}, Comm. Pure Appl. Math. \textbf{57} (2004), 657--703. \href{https://doi.org/10.1002/cpa.20015}{DOI}.

\bibitem{LS3}
P.~G. LeFloch and J. Smulevici, \emph{Future asymptotics and geodesic completeness of polarized $T^2$-symmetric spacetimes}, Anal. PDE \textbf{9} (2016), 363--395. \href{https://doi.org/10.2140/apde.2016.9.363}{DOI}.

\bibitem{RI}
H. Ringstr\"om, \emph{Instability of spatially homogeneous solutions in the class of $T^2$-symmetric solutions to Einstein's vacuum equations}, Comm. Math. Phys. \textbf{334} (2015), 1299--1375. \href{https://doi.org/10.1007/s00220-014-2258-8}{DOI}.

\bibitem{BIL}
B.~K. Berger, J. Isenberg and A. Layne, \emph{Stability within $T^2$-symmetric expanding spacetimes}, Ann. Henri Poincar\'e \textbf{21} (2020), 675--703. \href{https://doi.org/10.1007/s00023-019-00870-8}{DOI}.

\bibitem{YLG}
Yangcheng Li, \emph{Past geodesic incompleteness and strong curvature singularities in $T^2$-symmetric vacuum spacetimes}, preprint (2026). \href{https://hexagonmath.org/2612.03329v1}{Hexagon 2612.03329v1}.

\bibitem{Long}
\emph{Breaking local spatial homogeneity at infinitely many curvature transitions}, unpublished research manuscript, 502-page version, 9 December 2026.

\bibitem{Kasner}
E. Kasner, \emph{Geometrical theorems on Einstein's cosmological equations}, Amer. J. Math. \textbf{43} (1921), 217--221. \href{https://doi.org/10.2307/2370192}{DOI}.

\bibitem{Taub}
A.~H. Taub, \emph{Empty space-times admitting a three parameter group of motions}, Ann. of Math. (2) \textbf{53} (1951), 472--490. \href{https://doi.org/10.2307/1969567}{DOI}.

\bibitem{BKL}
V.~A. Belinskii, I.~M. Khalatnikov and E.~M. Lifshitz, \emph{Oscillatory approach to a singular point in the relativistic cosmology}, Adv. Phys. \textbf{19} (1970), 525--573. \href{https://doi.org/10.1080/00018737000101171}{DOI}.

\bibitem{BKL82}
V.~A. Belinskii, I.~M. Khalatnikov and E.~M. Lifshitz, \emph{A general solution of the Einstein equations with a time singularity}, Adv. Phys. \textbf{31} (1982), 639--667. \href{https://doi.org/10.1080/00018738200101428}{DOI}.

\bibitem{DHN}
T. Damour, M. Henneaux and H. Nicolai, \emph{Cosmological billiards}, Class. Quantum Grav. \textbf{20} (2003), R145--R200. \href{https://doi.org/10.1088/0264-9381/20/9/201}{DOI}.

\bibitem{UEWE}
C. Uggla, H. van Elst, J. Wainwright and G.~F.~R. Ellis, \emph{Past attractor in inhomogeneous cosmology}, Phys. Rev. D \textbf{68} (2003), 103502. \href{https://doi.org/10.1103/PhysRevD.68.103502}{DOI}.

\bibitem{WIB}
M. Weaver, J. Isenberg and B.~K. Berger, \emph{Mixmaster behavior in inhomogeneous cosmological spacetimes}, Phys. Rev. Lett. \textbf{80} (1998), 2984--2987. \href{https://doi.org/10.1103/physrevlett.80.2984}{DOI}.

\bibitem{BIW}
B.~K. Berger, J. Isenberg and M. Weaver, \emph{Oscillatory approach to the singularity in vacuum spacetimes with $T^2$ isometry}, Phys. Rev. D \textbf{64} (2001), 084006. \href{https://doi.org/10.1103/PhysRevD.64.084006}{DOI}. Erratum, \emph{Phys. Rev. D} \textbf{67} (2003), 129901. \href{https://doi.org/10.1103/PhysRevD.67.129901}{DOI}.

\bibitem{Berger}
B.~K. Berger, \emph{Hunting local Mixmaster dynamics in spatially inhomogeneous cosmologies}, Class. Quantum Grav. \textbf{21} (2004), S81--S95. \href{https://doi.org/10.1088/0264-9381/21/3/006}{DOI}.

\bibitem{BM}
B.~K. Berger and V. Moncrief, \emph{Exact $U(1)$ symmetric cosmologies with local Mixmaster dynamics}, Phys. Rev. D \textbf{62} (2000), 023509. \href{https://doi.org/10.1103/PhysRevD.62.023509}{DOI}.

\bibitem{Li}
Warren Li, \emph{BKL bounces outside homogeneity: Gowdy symmetric spacetimes}, preprint, August 2024. \href{https://arxiv.org/abs/2408.12427v1}{arXiv:2408.12427v1}.

\bibitem{Count}
D. Zhao, \emph{Counting BKL bounces in vacuum Gowdy spacetimes}, preprint (2026). \href{https://arxiv.org/abs/2612.34109}{arXiv:2612.34109}.

\bibitem{YK}
Yi-kun Li, \emph{Tidal returns and the instability of oscillatory singularities in vacuum cosmology}, preprint (2026). \href{https://hexagonmath.org/2612.03823v2}{Hexagon 2612.03823v2}.

\bibitem{Short}
D. Zhao, \emph{Infinitely many Bianchi II transitions in inhomogeneous $\mathbb T^2$-symmetric vacuum spacetimes}, preprint (2026). \href{https://hexagonmath.org/2612.04802v1}{Hexagon 2612.04802v1}.

\bibitem{Burnett}
G.~A. Burnett, \emph{The high-frequency limit in general relativity}, J. Math. Phys. \textbf{30} (1989), 90--96. \href{https://doi.org/10.1063/1.528594}{DOI}.

\bibitem{GW}
S.~R. Green and R.~M. Wald, \emph{Examples of backreaction of small-scale inhomogeneities in cosmology}, Phys. Rev. D \textbf{87} (2013), 124037. \href{https://doi.org/10.1103/physrevd.87.124037}{DOI}.

\bibitem{HL}
C. Huneau and J. Luk, \emph{High-frequency backreaction for the Einstein equations under polarized $U(1)$-symmetry}, Duke Math. J. \textbf{167} (2018), 3315--3402. \href{https://doi.org/10.1215/00127094-2018-0035}{DOI}.

\bibitem{LL}
B. Le Floch and P.~G. LeFloch, \emph{Compensated compactness and corrector stress tensor for the Einstein equations in $\mathbb T^2$ symmetry}, Port. Math. \textbf{77} (2020), 409--421. \href{https://doi.org/10.4171/pm/2057}{DOI}.

\bibitem{LLstab}
B. Le Floch and P.~G. LeFloch, \emph{Stability and instability of torus-symmetric Einstein spacetimes with square-integrable connection}, preprint (2026). \href{https://arxiv.org/abs/2605.31585}{arXiv:2605.31585}.

\bibitem{HL2}
C. Huneau and J. Luk, \emph{Trilinear compensated compactness and Burnett's conjecture in general relativity}, Ann. Sci. \'Ec. Norm. Sup\'er. (4) \textbf{57} (2024), 385--472. \href{https://doi.org/10.24033/asens.2577}{DOI}.

\bibitem{GT}
A. Guerra and R. Teixeira da Costa, \emph{Oscillations in wave map systems and homogenization of the Einstein equations in symmetry}, Arch. Ration. Mech. Anal. \textbf{249} (2025), 9. \href{https://doi.org/10.1007/s00205-024-02042-3}{DOI}.

\bibitem{CBG}
Y. Choquet-Bruhat and R. Geroch, \emph{Global aspects of the Cauchy problem in general relativity}, Comm. Math. Phys. \textbf{14} (1969), 329--335. \href{https://doi.org/10.1007/BF01645389}{DOI}.

\bibitem{Sbierski}
J. Sbierski, \emph{On the existence of a maximal Cauchy development for the Einstein equations: a dezornification}, Ann. Henri Poincar\'e \textbf{17} (2016), 301--329. \href{https://doi.org/10.1007/s00023-015-0401-5}{DOI}.

\bibitem{BM93}
B.~K. Berger and V. Moncrief, \emph{Numerical investigation of cosmological singularities}, Phys. Rev. D \textbf{48} (1993), 4676--4687. \href{https://doi.org/10.1103/physrevd.48.4676}{DOI}.

\bibitem{BG}
B.~K. Berger and D. Garfinkle, \emph{Phenomenology of the Gowdy universe on $T^3\times\mathbb R$}, Phys. Rev. D \textbf{57} (1998), 4767--4777. \href{https://doi.org/10.1103/physrevd.57.4767}{DOI}.

\bibitem{Garf}
D. Garfinkle and M. Weaver, \emph{High velocity spikes in Gowdy spacetimes}, Phys. Rev. D \textbf{67} (2003), 124009. \href{https://doi.org/10.1103/physrevd.67.124009}{DOI}.

\bibitem{AEU}
L. Andersson, H. van Elst and C. Uggla, \emph{Gowdy phenomenology in scale-invariant variables}, Class. Quantum Grav. \textbf{21} (2004), S29--S57. \href{https://doi.org/10.1088/0264-9381/21/3/003}{DOI}.

\bibitem{RW}
A.~D. Rendall and M. Weaver, \emph{Manufacture of Gowdy spacetimes with spikes}, Class. Quantum Grav. \textbf{18} (2001), 2959--2975. \href{https://doi.org/10.1088/0264-9381/18/15/310}{DOI}.

\bibitem{Geroch71}
R. Geroch, \emph{A method for generating solutions of Einstein's equations}, J. Math. Phys. \textbf{12} (1971), 918--924. \href{https://doi.org/10.1063/1.1665681}{DOI}.

\bibitem{Moncrief}
V. Moncrief, \emph{Reduction of Einstein's equations for vacuum space-times with spacelike $U(1)$ isometry groups}, Ann. Physics \textbf{167} (1986), 118--142. \href{https://doi.org/10.1016/S0003-4916(86)80009-4}{DOI}.

\bibitem{LimSpike}
W.~C. Lim, \emph{New explicit spike solutions---non-local component of the generalized Mixmaster attractor}, Class. Quantum Grav. \textbf{25} (2008), 045014. \href{https://doi.org/10.1088/0264-9381/25/4/045014}{DOI}.

\bibitem{LimOT}
W.~C. Lim, \emph{Non-orthogonally transitive $G_2$ spike solution}, Class. Quantum Grav. \textbf{32} (2015), 162001. \href{https://doi.org/10.1088/0264-9381/32/16/162001}{DOI}.

\bibitem{C91}
P.~T. Chru\'sciel, \emph{On uniqueness in the large of solutions of Einstein's equations (\lq\lq strong cosmic censorship\rq\rq)}, Proc. Centre Math. Appl. Austral. Nat. Univ. \textbf{27}, Canberra, 1991. \href{https://maths.anu.edu.au/research/cma-proceedings/uniqueness-large-solutions-einsteins-equations-strong-cosmic-censorship}{ANU}.

\bibitem{GM}
B. Grubi\v{s}i\'c and V. Moncrief, \emph{Asymptotic behavior of the $T^3\times\mathbb R$ Gowdy space-times}, Phys. Rev. D \textbf{47} (1993), 2371--2382. \href{https://doi.org/10.1103/physrevd.47.2371}{DOI}.

\bibitem{Rendall}
A.~D. Rendall, \emph{Dynamics of solutions of the Einstein equations with twisted Gowdy symmetry}, J. Geom. Phys. \textbf{62} (2012), 569--577. \href{https://doi.org/10.1016/j.geomphys.2011.04.016}{DOI}.

\bibitem{BC}
J. Baker and M. Campanelli, \emph{Making use of geometrical invariants in black hole collisions}, Phys. Rev. D \textbf{62} (2000), 127501. \href{https://doi.org/10.1103/PhysRevD.62.127501}{DOI}.

\bibitem{CCBP}
C. Cherubini, D. Bini, M. Bruni and Z. Perj\'es, \emph{The speciality index as invariant indicator in the BKL Mixmaster dynamics}, Class. Quantum Grav. \textbf{22} (2005), 1763--1768. \href{https://doi.org/10.1088/0264-9381/22/9/018}{DOI}.

\bibitem{BCJ}
D. Bini, C. Cherubini and R.~T. Jantzen, \emph{The Lifshitz--Khalatnikov Kasner index parametrization and the Weyl tensor}, Nuovo Cimento B \textbf{122} (2007), 521--536. \href{https://arxiv.org/abs/0710.4902}{arXiv:0710.4902}.

\bibitem{BCGJ}
D. Bini, C. Cherubini, A. Geralico and R.~T. Jantzen, \emph{Electrocardiogram of the Mixmaster universe}, Class. Quantum Grav. \textbf{26} (2009), 025012. \href{https://doi.org/10.1088/0264-9381/26/2/025012}{DOI}.

\bibitem{CS}
G.~T. Cargo and O. Shisha, \emph{The Bernstein form of a polynomial}, J. Res. Nat. Bur. Standards Sect. B \textbf{70B} (1966), 79--81. \href{https://doi.org/10.6028/jres.070B.005}{DOI}.

\bibitem{TG}
J. Titi and J. Garloff, \emph{Fast determination of the tensorial and simplicial Bernstein forms of multivariate polynomials and rational functions}, Reliable Computing \textbf{25} (2017), 24--37. \href{https://www.reliable-computing.org/reliable-computing-25-pp-024-037.pdf}{Full text}.

\bibitem{RV}
H. Ringstr\"om, \emph{Existence of an asymptotic velocity and implications for the asymptotic behavior in the direction of the singularity in $T^3$-Gowdy}, Comm. Pure Appl. Math. \textbf{59} (2006), 977--1041. \href{https://doi.org/10.1002/cpa.20105}{DOI}.

\bibitem{Lott20}
J. Lott, \emph{On the initial geometry of a vacuum cosmological spacetime}, Class. Quantum Grav. \textbf{37} (2020), 085017. \href{https://doi.org/10.1088/1361-6382/ab77eb}{DOI}.

\bibitem{IM}
J. Isenberg and V. Moncrief, \emph{Asymptotic behavior of the gravitational field and the nature of singularities in Gowdy spacetimes}, Ann. Physics \textbf{199} (1990), 84--122. \href{https://doi.org/10.1016/0003-4916(90)90369-y}{DOI}.

\bibitem{KR}
S. Kichenassamy and A.~D. Rendall, \emph{Analytic description of singularities in Gowdy spacetimes}, Class. Quantum Grav. \textbf{15} (1998), 1339--1355. \href{https://doi.org/10.1088/0264-9381/15/5/016}{DOI}.

\bibitem{IK}
J. Isenberg and S. Kichenassamy, \emph{Asymptotic behavior in polarized $T^2$-symmetric vacuum space-times}, J. Math. Phys. \textbf{40} (1999), 340--352. \href{https://doi.org/10.1063/1.532775}{DOI}.

\bibitem{CI}
A. Clausen and J. Isenberg, \emph{Areal foliation and asymptotically velocity-term dominated behavior in $T^2$ symmetric space-times with positive cosmological constant}, J. Math. Phys. \textbf{48} (2007), 082501. \href{https://doi.org/10.1063/1.2767534}{DOI}.

\bibitem{ABIL}
E. Ames, F. Beyer, J. Isenberg and P.~G. LeFloch, \emph{Quasilinear hyperbolic Fuchsian systems and AVTD behavior in $T^2$-symmetric vacuum spacetimes}, Ann. Henri Poincar\'e \textbf{14} (2013), 1445--1523. \href{https://doi.org/10.1007/s00023-012-0228-2}{DOI}.

\bibitem{ABIO}
E. Ames, F. Beyer, J. Isenberg and T.~A. Oliynyk, \emph{Stability of AVTD behavior within the polarized $\mathbb T^2$-symmetric vacuum spacetimes}, Ann. Henri Poincar\'e \textbf{23} (2022), 2299--2343. \href{https://doi.org/10.1007/s00023-021-01142-0}{DOI}.

\bibitem{ABIO2}
E. Ames, F. Beyer, J. Isenberg and T.~A. Oliynyk, \emph{Stability of asymptotic behaviour within polarized $T^2$-symmetric vacuum solutions with cosmological constant}, Philos. Trans. Roy. Soc. A \textbf{380} (2022), 20210173. \href{https://doi.org/10.1098/rsta.2021.0173}{DOI}.

\bibitem{Lott}
J. Lott, \emph{Kasner-like regions near crushing singularities}, Class. Quantum Grav. \textbf{38} (2021), 055005. \href{https://doi.org/10.1088/1361-6382/abd3e1}{DOI}.

\bibitem{PS}
D.~N. Page and A.~A. Shoom, \emph{Local invariants vanishing on stationary horizons: a diagnostic for locating black holes}, Phys. Rev. Lett. \textbf{114} (2015), 141102. \href{https://doi.org/10.1103/PhysRevLett.114.141102}{DOI}.

\bibitem{GS}
G.~J. Galloway and D.~A. Solis, \emph{Uniqueness of de Sitter space}, Class. Quantum Grav. \textbf{24} (2007), 3125--3138. \href{https://doi.org/10.1088/0264-9381/24/11/021}{DOI}.

\bibitem{YKspace}
Yi-kun Li, \emph{Spatial chaos and four free functions at oscillatory vacuum singularities}, preprint (2026). \href{https://hexagonmath.org/2612.06071v1}{Hexagon 2612.06071v1}.

\bibitem{LAGP}
W.~C. Lim, L. Andersson, D. Garfinkle and F. Pretorius, \emph{Spikes in the Mixmaster regime of $G_2$ cosmologies}, Phys. Rev. D \textbf{79} (2009), 123526. \href{https://doi.org/10.1103/PhysRevD.79.123526}{DOI}.

\bibitem{LimN}
W.~C. Lim, \emph{Numerical confirmations of joint spike transitions in $G_2$ cosmologies}, Class. Quantum Grav. \textbf{39} (2022), 065001. \href{https://doi.org/10.1088/1361-6382/ac5011}{DOI}.

\bibitem{HUL}
J.~M. Heinzle, C. Uggla and W.~C. Lim, \emph{Spike oscillations}, Phys. Rev. D \textbf{86} (2012), 104049. \href{https://doi.org/10.1103/PhysRevD.86.104049}{DOI}.

\bibitem{HUspike}
J.~M. Heinzle and C. Uggla, \emph{Spike statistics}, Gen. Relativ. Gravit. \textbf{45} (2013), 939--957. \href{https://doi.org/10.1007/s10714-013-1523-z}{DOI}.

\bibitem{Geroch}
R. Geroch, \emph{Limits of spacetimes}, Comm. Math. Phys. \textbf{13} (1969), 180--193. \href{https://doi.org/10.1007/BF01645486}{DOI}.

\bibitem{YKstable}
Yi-kun Li, \emph{Stability of BKL oscillations in vacuum without symmetry}, preprint (2026). \href{https://hexagonmath.org/2612.10818v2}{Hexagon 2612.10818v2}.

\bibitem{RingIX}
H. Ringstr\"om, \emph{The Bianchi IX attractor}, Ann. Henri Poincar\'e \textbf{2} (2001), 405--500. \href{https://doi.org/10.1007/PL00001041}{DOI}.

\bibitem{HU}
J.~M. Heinzle and C. Uggla, \emph{Mixmaster: fact and belief}, Class. Quantum Grav. \textbf{26} (2009), 075016. \href{https://doi.org/10.1088/0264-9381/26/7/075016}{DOI}.

\bibitem{Brehm}
B. Brehm, \emph{Bianchi VIII and IX vacuum cosmologies: almost every solution forms particle horizons and converges to the Mixmaster attractor}, preprint (2016). \href{https://arxiv.org/abs/1606.08058}{arXiv:1606.08058}.

\bibitem{LHWG}
S. Liebscher, J. H\"arterich, K. Webster and M. Georgi, \emph{Ancient dynamics in Bianchi models: approach to periodic cycles}, Comm. Math. Phys. \textbf{305} (2011), 59--83. \href{https://doi.org/10.1007/s00220-011-1248-3}{DOI}.

\bibitem{Buchner}
J. Buchner, \emph{$C^1$-stable-manifolds for periodic heteroclinic chains in Bianchi IX: symbolic computations and statistical properties}, preprint (2025). \href{https://arxiv.org/abs/2503.02664}{arXiv:2503.02664}.

\bibitem{LRT}
S. Liebscher, A.~D. Rendall and S.~B. Tchapnda, \emph{Oscillatory singularities in Bianchi models with magnetic fields}, Ann. Henri Poincar\'e \textbf{14} (2013), 1043--1075. \href{https://doi.org/10.1007/s00023-012-0207-7}{DOI}.

\bibitem{Beguin}
F. B\'eguin, \emph{Aperiodic oscillatory asymptotic behavior for some Bianchi spacetimes}, Class. Quantum Grav. \textbf{27} (2010), 185005. \href{https://doi.org/10.1088/0264-9381/27/18/185005}{DOI}.

\bibitem{RT}
M. Reiterer and E. Trubowitz, \emph{The BKL conjectures for spatially homogeneous spacetimes}, preprint (2010). \href{https://arxiv.org/abs/1005.4908v2}{arXiv:1005.4908v2}.

\bibitem{BD}
F. B\'eguin and T. Dutilleul, \emph{Chaotic dynamics of spatially homogeneous spacetimes}, Comm. Math. Phys. \textbf{399} (2023), 737--927. \href{https://doi.org/10.1007/s00220-022-04583-8}{DOI}.

\bibitem{LU}
P. Lappicy and C. Uggla, \emph{Oscillatory spacelike singularities: the Bianchi type $\mathrm{VI}_{-1/9}$ vacuum models}, Ann. Henri Poincar\'e (2026), online first. \href{https://doi.org/10.1007/s00023-026-01744-6}{DOI}.

\bibitem{KLKSS}
I.~M. Khalatnikov, E.~M. Lifshitz, K.~M. Khanin, L.~N. Shchur and Ya.~G. Sinai, \emph{On the stochasticity in relativistic cosmology}, J. Stat. Phys. \textbf{38} (1985), 97--114. \href{https://doi.org/10.1007/bf01017851}{DOI}.

\bibitem{DL}
T. Damour and O.~M. Lecian, \emph{Statistical properties of cosmological billiards}, Phys. Rev. D \textbf{83} (2011), 044038. \href{https://doi.org/10.1103/physrevd.83.044038}{DOI}.

\bibitem{YKera}
Yi-kun Li, \emph{Era statistics for the vacuum Bianchi IX flow}, preprint (2026). \href{https://hexagonmath.org/2611.00150v1}{Hexagon 2611.00150v1}.

\bibitem{YKpres}
Yi-kun Li, \emph{Prescribed BKL oscillations in vacuum spacetimes without local symmetries}, preprint (2026). \href{https://hexagonmath.org/2612.05769v1}{Hexagon 2612.05769v1}.

\bibitem{Forbidden}
D. Zhao and C. Liu, \emph{Forbidden transition sequences in an inhomogeneous vacuum cosmology}, unpublished manuscript and supplemental material.

\bibitem{DR}
M. Dafermos and A.~D. Rendall, \emph{Inextendibility of expanding cosmological models with symmetry}, Class. Quantum Grav. \textbf{22} (2005), L143--L147. \href{https://doi.org/10.1088/0264-9381/22/23/l01}{DOI}.

\bibitem{RSCC}
H. Ringstr\"om, \emph{Strong cosmic censorship in $T^3$-Gowdy spacetimes}, Ann. of Math. (2) \textbf{170} (2009), 1181--1240. \href{https://doi.org/10.4007/annals.2009.170.1181}{DOI}.

\bibitem{YLC}
Yangcheng Li, \emph{Zero-area rigidity and $C^2$-inextendibility of $T^2$-symmetric vacuum spacetimes with nonzero twist}, preprint (2026). \href{https://hexagonmath.org/2612.02703v1}{Hexagon 2612.02703v1}.

\bibitem{YLS}
Yangcheng Li, \emph{Sobolev inextendibility and connection concentration in $T^2$-symmetric vacuum spacetimes}, preprint (2026). \href{https://hexagonmath.org/2612.02729v1}{Hexagon 2612.02729v1}.

\bibitem{Miethke}
B. Miethke, \emph{$C^0$-inextendibility of the Kasner spacetime}, Master's thesis, University of Vienna, 2024. \href{https://arxiv.org/abs/2408.05257}{arXiv:2408.05257}.

\bibitem{Tanaka}
T. Tanaka, \emph{Local and global $C^0$-inextendibility of inhomogeneous asymptotically Kasner-like and Fournodavlos--Luk spacetimes}, preprint (2026). \href{https://hexagonmath.org/2612.08052v1}{Hexagon 2612.08052v1}.

\bibitem{BSirreg}
L. Barreira and J. Schmeling, \emph{Sets of ``non-typical'' points have full topological entropy and full Hausdorff dimension}, Israel J. Math. \textbf{116} (2000), 29--70. \href{https://doi.org/10.1007/BF02773211}{DOI}.

\bibitem{PSsat}
C.-E. Pfister and W. G. Sullivan, \emph{On the topological entropy of saturated sets}, Ergodic Theory Dynam. Systems \textbf{27} (2007), 929--956. \href{https://doi.org/10.1017/S0143385706000824}{DOI}.

\bibitem{DTirr}
D. Thompson, \emph{The irregular set for maps with the specification property has full topological pressure}, Dynamical Systems \textbf{25} (2010), 25--51. \href{https://doi.org/10.1080/14689360903156237}{DOI}.

\bibitem{TianIrr}
X. Tian, \emph{Topological pressure for the completely irregular set of Birkhoff averages}, Discrete Contin. Dyn. Syst. \textbf{37} (2017), 2745--2763. \href{https://doi.org/10.3934/dcds.2017118}{DOI}.
\end{thebibliography}
\end{document}